\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={Stock ML-KEM Keys Without a Dealer: Exact Shamir-shared FIPS 203 key generation, anchored release, and linear 2f-private Module-LWE fast paths},
  pdfauthor={Ember Arlynx},
  pdfsubject={Release 1 (2026-12-23)}]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=2.5pt,font=\scriptsize},
  grey/.style={fill=black!18},
  faint/.style={draw=black!45,text=black!55},
}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{plainish}{0.6ex}{0.6ex}{\itshape}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{plainish}
\newtheorem{lem}{Lemma}
\newtheorem{cor}[lem]{Corollary}
\newtheorem{prop}[lem]{Proposition}

\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheorem{athm}{Theorem}

\newcommand{\GF}{\mathrm{GF}}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\cca}{\mathrm{cca}}
\newcommand{\cpa}{\mathrm{cpa}}
\newcommand{\CBD}{\mathrm{CBD}}
\newcommand{\isa}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\lean}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\shat}{\hat{s}}
\newcommand{\that}{\hat{t}}
\newcommand{\ehat}{\hat{e}}
\newcommand{\Ahat}{\hat{A}}
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Rq}{R_q}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\ncap}{B}
\newcommand{\sh}[1]{\mathbf{#1}}
\newcommand{\shmu}{\boldsymbol{\mu}}
\newcommand{\kB}{\,kB}
\newcommand{\MB}{\,MB}

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries Stock ML-KEM Keys Without a Dealer\par}
\vspace{0.6ex}
{\large Exact Shamir-shared FIPS~203 key generation, anchored release,\\ and linear $2f$-private Module-LWE fast paths\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 23 December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \href{https://doi.org/10.5281/zenodo.25568610}{\texttt{doi:10.5281/zenodo.25568610}} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568609}{\texttt{doi:10.5281/zenodo.25568609}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
A BFT committee of $n = 3f+1$ validators can generate post-quantum threshold decryption keys for future outcomes
with constant-size ciphertexts and release a key once consensus decides its outcome. We derive the two protocols
that sit on opposite sides of Shamir's multiplication barrier. At Shamir degree $f$, validators sample shared
quadratic-residue bits to generate exact FIPS~203 ML-KEM-768 key pairs (1,088\,B ciphertexts) with an algebraic
implicit-rejection secret within $2^{-148}$ of uniform, identifiable abort via sealed on-chain ML-KEM-768 relays,
an assembled degree-$f$ square-check blind defeating post-coin corruption, interleaved Reed--Solomon pre-coin check
binding across packed degrees (554--612\,B/key at $n=100$), and pre-coin salted anchor fingerprints releasing keys
in 11.9\,ms at $n=2{,}000$. Raising collusion resistance to $2f$ forbids multiplication at $n = 3f+1$ and forces
linear dealing of Module-LWE contributions whose post-commitment signs pass a common random projection test; a
proved shifted Euclidean lower-tail lemma carries up to $n = 2{,}016$ validators at rank~4 (2,808\,B ciphertexts)
and $n = 2{,}457$ at rank~5 ($\ge 152.1$ quantum Core-SVP bits, 3,448\,B ciphertexts), while a per-round hash layer
attaches shares directly to Tendermint precommits at zero extra rounds. Adaptive simulations, active late-corruption
bounds, and consensus compositions for both regimes are machine-checked in Isabelle/CryptHOL, and we prove quantum
random-oracle reductions on paper.\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:intro}

One hundred validators run a BFT chain that settles sealed-bid auctions across 96 slots. Alice takes a slot's public
key, encrypts her bid without contacting the committee, and posts the ciphertext. Until consensus decides the slot's
outcome, no adversarial coalition should read her bid; once the block is decided, validators publish shares from
which anyone reconstructs the slot's secret key and decrypts. A companion paper~\cite{arlynx2026when} establishes
when a validator may publish its share without exposing undecided or losing slots, and a second companion
paper~\cite{arlynx2026ceremony} achieves setup-free release at ciphertexts that grow with the committee. This paper
addresses the complementary problem: generating committee-independent, constant-size post-quantum slot keys without
a trusted dealer.

Among $n = 3f+1$ validators ($n = 100, f = 33$ in our running example, scaling to $n = 2{,}000, f = 666$), one
algebraic obstruction governs every design choice: whether key generation multiplies secret-shared values. An
unmodified FIPS~203 ML-KEM-768 key~\cite{nist2024fips203} requires secret and error coefficients drawn from the
centred binomial distribution $\CBD_2$. Summing $n$ independent short dealer contributions produces variance $n$
rather than $1$, breaking standard conformance and leaving each dealer with partial knowledge of the noise. Exact
$\CBD_2$ sampling without a dealer must therefore generate fair bits in shared form via quadratic residues,
$b = (x/\sqrt{x^2} + 1)/2$, which multiplies $x$ by itself. Because the product of two degree-$d$ polynomials has
degree $2d$ and $n - f = 2f+1$ honest validators determine polynomials of degree at most $2f$, any dealer-free
protocol that multiplies shares under $f$ Byzantine faults is pinned to Shamir degree $d \le f$ (collusion privacy
against $f$ validators).

Conversely, raising collusion resistance from $f$ to $2f$---so that decrypting an unreleased bid requires $2f+1 = 67$
validators in the example, as many as deciding a block---forbids share multiplication altogether, since $2(2f) = 4f$
exceeds $3f+1$~\cite{hirt2011graceful}. Key generation at degree $2f$ is forced to be linear: every validator deals a
short Module-LWE secret at degree $2f$, and the slot key is a signed sum of those contributions. At degree $2f$ the
$2f+1$ honest shares also lose error-correcting redundancy at release, forcing individual share verification and
enabling a hash-based per-round key layer that piggybacks slot shares directly onto Tendermint precommits.

\para{Setting and threat model.} Validators $0, \dots, n-1$ ($n = 3f+1$) communicate over pairwise authenticated
confidential links and a synchronous BFT bulletin board (the chain) whose rounds close finalized in order. Posts are
authenticated with ML-DSA-65~\cite{nist2024fips204}; hashes use SHA3-256, Keccak-256, and SHAKE256 on disjoint
domain-separated prefixes. An adversary adaptively corrupts up to $f$ Byzantine validators, sees honest round
messages before sending its own (rushing), and may delay up to $f - |\text{corrupt}|$ honest validators (\emph{late}
validators; corrupt and late validators together are \emph{faulty} and number at most $f$). Honest validators erase
designated transient state before public openings. In the degree-$2f$ regime we additionally allow up to $f$
honest-but-curious validators that follow the protocol while leaking their state, yielding coalitions of size up to
$2f$.

\para{Contributions.} We present and machine-check both sides of this threshold boundary:
\begin{enumerate}
\item \emph{Exact dealer-free ML-KEM-768 at degree $f$ (Section~\ref{sec:unpacked}).} Shared quadratic-residue bits
  and 34 unhashed base-$q$ elements ($q = 3329$) yield exact $\CBD_2$ keys and an implicit-rejection secret $z$
  within $2^{-148}$ of uniform. Replacing dealt degree-$2f$ blinds by an assembled blind
  $Z_c(X) = \sum_{l<f} X^{l+1} b_{l,c}(X)$ built from $13f$ degree-$f$ rows (+960\,B/validator/session at $n=100$)
  closes post-coin late-set grinding, while sealed ML-KEM-768 on-chain relays prevent false complaints from leaking
  Vandermonde dealing points.
\item \emph{Unconditional packed check binding and anchored release (Section~\ref{sec:packed}).} Packing $(\ell,
  \ell_s) = (12, 8)$ keys at $n=100$ and $(192, 128)$ at $n=2{,}000$ cuts traffic to 4.65\kB/key at $n=100$. An
  honest-committer coset-FFT interleaved Reed--Solomon commitment ($N = 3{,}072, T = 39$, $2^{-132.2}$ binding
  error, 553.7--612.4\,B/generated key at $n=100$, zero extra rounds) collapses late-corruption soundness across all
  packed degrees $(D, D_s, D_c)$ unconditionally to $3329^{-13}$. Pre-coin salted Merkle leaves paired with
  post-coin $\GF(3329^{13})$ fingerprints reconstruct keys from any $d_{\mathrm{stored}}+1$ valid votes in 11.9\,ms
  at $n=2{,}000$ (replacing 3.5--5.5\,s list decoding).
\item \emph{Linear $2f$-private Module-LWE slot keys and precommit layering (Section~\ref{sec:tske}).} Post-commit
  sign selection via a common random projection bounds the summed key norm below $\ncap = 12{,}538$ at a 20-bit
  modulus ($q = 737{,}281$) for up to $n = 2{,}016$ all-dealing validators at rank~4 (2,808\,B ciphertexts) and
  $n = 2{,}457$ full-$2f$ validators at quantum-parity rank~5 ($\ge 152.1$ quantum Core-SVP bits, 3,448\,B
  ciphertexts), backed by a proved shifted Euclidean lower-tail lemma and a persisted cross-pool fault record. A
  per-round key layer attaches shares to Tendermint precommits with zero extra release rounds.
\item \emph{Mechanized proofs and QROM reductions (Sections~\ref{sec:security}--\ref{sec:proved}).} Key distribution,
  adaptive simulation, active check soundness---including machine-checked Isabelle2026 proofs of both unpacked
  assembled-blind late-corruption soundness and packed pre-coin binding soundness---and Tendermint composition are
  verified in CryptHOL~\cite{basin2020crypthol}, paired with quantum random-oracle reductions on paper.
\end{enumerate}

\section{Exact FIPS~203 Keys at Degree \texorpdfstring{$f$}{f}}\label{sec:unpacked}

\para{Algebraic structure of an ML-KEM-768 key.} Over $R_q = \GF(q)[X]/(X^{256}+1)$ with $q = 3329$, FIPS~203 expands
a public seed $\rho \in \{0,1\}^{256}$ into $\Ahat \in R_q^{3 \times 3}$, draws $s, e \in R_q^3$ (1,536 coefficients
in total) with each coefficient distributed as $(b_0 + b_1) - (b_2 + b_3) \sim \CBD_2$ for independent fair bits
$b_i$, sets $\that = \Ahat\shat + \ehat$ in the NTT domain, and forms
\begin{gather*}
 ek = \mathrm{ByteEncode}_{12}(\that) \,\|\, \rho, \\
 dk = \mathrm{ByteEncode}_{12}(\shat) \,\|\, ek \,\|\, H(ek) \,\|\, z ,
\end{gather*}
where $z \in \{0,1\}^{256}$ produces implicit-rejection outputs $J(z \,\|\, c)$ on malformed ciphertexts $c$.

\para{Quadratic-residue bits and algebraic $z$.} Because $q = 3329$ is an odd prime, squaring maps the $3328$ nonzero
residues two-to-one onto the $1664$ quadratic residues: each nonzero square $y = x^2$ has a unique canonical root
$c \in [1, 1664]$, and $x/c \in \{-1, +1\}$ is independent of $y$~\cite{damgard2013practical}. Opening $y = x^2$
for a uniform nonzero degree-$f$ sharing $x$ lets every validator locally form its degree-$f$ bit share
$b = (x/c + 1)/2 \in \{0, 1\}$. Since $\CBD_2$ differences, the NTT, and multiplication by public $\Ahat$ are
$\GF(q)$-linear, 6,144 squarings and zero further multiplications yield degree-$f$ shares of exact $\CBD_2$ vectors
$(\shat, \ehat)$ and $\that = \Ahat\shat + \ehat$ (Result~\ref{res:exact}).

Unlike $\shat$, which is constrained publicly by $\that - \Ahat\shat = \ehat \in [-2,2]^{768}$, nothing in $ek$
constrains $z$. Evaluating SHAKE or SHA3 inside MPC would cost thousands of nonlinear gates; instead, validators
extract 34 auxiliary uniform degree-$f$ sharings $r_0, \dots, r_{33} \in \GF(q)$ per key, never squared or opened,
and define
\begin{equation}\label{eq:z}
  z = \Bigl(\,\sum_{i < 34} r_i\, q^{\,i}\Bigr) \bmod 2^{256} .
\end{equation}
Because $q^{34} \approx 2^{397.8}$ exceeds $2^{256}$ by $141.8$ bits, the residue modulo $2^{256}$ has exact
statistical distance $\zeta_{34} < 2^{-148.5}$ from uniform without any cryptographic assumption. Each validator
stores $(\shat, r)$: $768 + 34 = 802$ field elements (1,203\,B).

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \def\h{0.62}
  \foreach \name/\x/\st/\lab in {
      Deal/0/grey/{sharings,\\ pair seeds},
      Square/2/grey/{masked\\ squares},
      Announce/4//{the squares\\ $y = x^2$},
      Commit/6//{coin hash,\\ anchor root},
      Reveal/8//{coin string;\\ challenge},
      Check/10//{C1, square C3,\\ anchor $\psi$}} {
    \node[bx,\st,minimum width=1.8cm,minimum height=\h cm,anchor=south west] at (\x,0) {\name};
    \node[lbl,anchor=south,align=center] at (\x+0.9,0.72) {\lab};
  }
  \node[bx,faint,dashed,minimum width=2.2cm,minimum height=\h cm,anchor=south west] at (12.4,0) {Erase, wait $\Delta$};
  \node[bx,minimum width=1.8cm,minimum height=\h cm,anchor=south west] at (15.2,0) {Open};
  \node[lbl,anchor=south,align=center] at (16.1,0.72) {shares\\ of $\hat t$};
  \draw[dashed] (12.1,-1.3) -- (12.1,1.95);
  \draw[dashed] (14.9,-1.3) -- (14.9,1.95);
  \node[lbl,anchor=north west] at (12.15,1.95) {no abort from here on};
  \node[lbl,anchor=north west] at (14.95,1.95) {$\hat t$ visible};
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (0,-0.12) -- (11.8,-0.12);
  \node[lbl,anchor=north,align=center] at (5.9,-0.32) {a failed check, a withheld string or an unanswered complaint ends the session:\\
     it is published and replayed, a faulty validator is excluded, and a new session starts};
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (12.4,-0.12) -- (14.6,-0.12);
  \node[lbl,anchor=north,align=center] at (13.5,-0.32) {all honest\\ validators erase};
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (15.2,-0.12) -- (17.0,-0.12);
  \node[lbl,anchor=north,align=center] at (16.1,-0.32) {decoded with\\ $f$ wrong posts};
\end{tikzpicture}
\caption{The ten-round unpacked degree-$f$ session. Grey rounds carry point-to-point messages signed under per-round
Merkle roots and are each followed by complaint/answer slots (Table~\ref{tab:rounds}); all checks and anchor
fingerprints precede the erasure barrier $\Delta$, after which output opening cannot abort.}\label{fig:session}
\end{figure*}

\begin{table}[t]
\caption{Rounds of the unpacked degree-$f$ session.}\label{tab:rounds}
\centering\small
\begin{tabularx}{\columnwidth}{@{}rl>{\RR}X@{}}
\toprule
 & Round & Content \\
\midrule
1 & Deal & degree-$f$ sharings and 257-bit pair seeds, point to point \\
2 & Complain & missing deals named; senders post sealed ML-KEM-768 relays \\
3 & Square & pairwise-masked Lagrange square shares to rotating collectors \\
4 & Complain & missing square shares named and answered via sealed relays \\
5 & Announce & collectors post $y_m = x_m(0)^2$; zero squares take spare rows \\
6 & Commit & each validator posts coin hash and salted anchor Merkle root \\
7 & Reveal & coin preimages revealed; session coin derived via SHA3-256 \\
8 & Check & degree-$f$ check C1, assembled-blind square check C3, anchor $\psi$ \\
9 & Erase & quiet wait $\Delta$: all seeds, rows, and inboxes zeroized \\
10 & Open & shares of $\that$ posted and Reed--Solomon decoded at degree $f$ \\
\bottomrule
\end{tabularx}
\end{table}

\para{The unpacked session.} Figure~\ref{fig:session} and Table~\ref{tab:rounds} summarize the ten-round session. In
\emph{Deal}, every validator deals degree-$f$ random sharings, and all validators extract $n - f$ uniform rows per
chunk via a public Vandermonde matrix~\cite{damgard2007scalable} ($67$ rows per $100$ deals in the example), covering
bit candidates, spare rows for the $1/3329$ zero-square rate, $34$ $r$-rows per key, check blinds, and per-key anchor
masks. In \emph{Square}, for each bit candidate a rotating basis of $2f+1$ validators ($67$ in the example, containing
at least $f+1 = 34$ honest members) sends its collector $\lambda_i x_i^2 + m_i$, where $\lambda_i$ is the Lagrange
weight at zero and $m_i$ cancels pairwise via SHAKE256 streams seeded during \emph{Deal}; the collector posts the sum
$y = x(0)^2$ in \emph{Announce}. After commit--reveal fixes the session coin (\emph{Commit}--\emph{Reveal}),
validators post blinded $\GF(3329^{13})$ check combinations in \emph{Check}, wait $\Delta$ in \emph{Erase} so every
honest validator wipes its pre-opening state before any share of $\that$ appears, and decode $\that$ in \emph{Open}
against up to $f$ wrong or missing posts.

\para{Assembled square blind and post-coin corruption.} A check must never rely on a blind dealt directly at degree
$2f$. Suppose $a$ validators are corrupt when the coin is revealed ($|H| = n - a$ honest) and the adversary corrupts
a set $S \subseteq H$ of up to $e = f - a$ validators \emph{after} reading the challenge $\gamma$. At $e = f - a$,
$|H \setminus S| = 2f+1$: \emph{any} $2f+1$ field values lie on a unique degree-$2f$ polynomial, so a degree-$2f$ test
carries zero redundancy on $H \setminus S$ and reduces to a single linear equation---that the interpolant through
$H \setminus S$ vanishes at zero. If corrupt dealers inject an off-degree error such as $\alpha_j^{2f+1}$ onto a
dealt degree-$2f$ blind and announce a wrong square, each of the $\binom{|H|}{e}$ late sets $S$ induces its own
interpolant value at zero (e.g.\ at $n = 13, f = 4, a = 1, e = 3$, 126 distinct challenge values across 220 triples,
and 220 of 220 under general errors), letting the adversary pick $S$ to match $\gamma$; at $n \ge 337$,
$\binom{n}{f}/3329^{13} > 1$ and soundness vanishes completely.

By contrast, a sharing dealt at degree $f$ satisfies the unique-decoding inequality $2e + f + 1 \le n - a$ for every
$a \le f$. When the degree-$f$ check C1 passes outside its proximity-gap bad event $E_{\mathrm{deg}}$, every checked
row agrees on $H \setminus S$ with one unique degree-$f$ polynomial that is fixed \emph{before} $S$ is chosen. We
therefore eliminate the degree-$2f$ dealt family (and its check C2) altogether: the session extracts $13f$ extra
degree-$f$ rows $b_{l,c}$ ($l < f, c < 13$) in family~0, covered by C1, and validator $j$ at point $\alpha_j$
evaluates its square-check blind locally as
\begin{equation}\label{eq:asmblind}
  Z_c(\alpha_j) \;=\; \sum_{l < f} \alpha_j^{\,l+1}\, b_{l,c}(\alpha_j) .
\end{equation}
Each polynomial $Z_c(X) = \sum_{l<f} X^{l+1} b_{l,c}(X)$ has degree at most $2f$ and vanishes at $X = 0$ by
construction. Outside $E_{\mathrm{deg}}$, the $\ge 2f+1$ honest validators in $H \setminus S$ post evaluations of one
predetermined degree-$2f$ polynomial $G_c(X) = Z_c(X) + \sum_m \gamma^{\mathrm{sq}}_{c,m}(P_m(X)^2 - y_m)$, pinning
$G_c$ independently of $S$ and collapsing C3 to its static error $3329^{-13}$. Using all $f$ rows per coordinate is
essential for privacy: given $c \le f$ corrupt shares with vanishing polynomial $V_C(X)$, each $b_{l,c}$ has freedom
$V_C(X) h_l(X)$ ($\deg h_l \le f - c$), and $(h_0, \dots, h_{f-1}) \mapsto \sum_{l<f} X^l h_l(X)$ surjects linearly
onto all polynomials of degree $\le 2f - c - 1$, matching an ideal degree-$2f$ zero-at-zero blind exactly
(\isa{asm\_blind\_freedom\_uniform}). At $n = 100$ this repair adds 960\,B sent per validator per session (zero rounds)
and bounds joint per-attempt late-corruption failure by
\begin{equation}\label{eq:late}
  \varepsilon_{\mathrm{late}} \;\le\; \frac{R\bigl((2e + f + 1)e + 1\bigr) + e + 1}{3329^{13}}
\end{equation}
(\isa{assembled\_blind\_late\_sound\_3329}; $< 2^{-124}$ for an 8-key session at $n = 100$ with $R = 50{,}043$ rows,
and $O(n/3329^{13}) \approx 2^{-143.3}$ under the tighter constant $2|H|/|K|$ of Ben-Sasson et
al.~\cite[Theorem~3.1, \S8.1]{bensasson2020proximity}).

\para{Identifiable abort and sealed ML-KEM-768 relays.} Key generation has no private inputs, so any failed check
triggers public replay~\cite{ishai2014identifiable,baum2020efficient}: validators publish their session seeds and
received messages, and deterministic replay convicts any validator whose signed traffic contradicts its program
(\emph{blamed}, slashable) while excluding silent or late validators (\emph{absent}, unpenalized) without ever blaming
an honest validator that waits for prior rounds to finalize (Result~\ref{res:dispute}).

A subtle leakage arises during normal runs if a corrupt recipient falsely complains that an honest sender withheld a
point-to-point message: posting the answer in cleartext on the chain would expose honest share evaluations to an
$f$-coalition before \emph{Erase}. Each validator $j$ therefore pre-commits a signed Merkle root over one-time
ML-KEM-768 relay public keys and seed hashes $(\mathit{pk}_{i \to j}, H(d_{i \to j}))$ derived for every sender $i$
and round. Any on-chain answer or disputed-pair link travels as a \texttt{SealedRelay} carrying the outer Merkle path
under $i$'s signed round root together with $\mathit{ct} \leftarrow \mathrm{ML\text{-}KEM.Encaps}(\mathit{pk}_{i\to j})$
(1,088\,B) and the AEAD-encrypted $(32\text{-B salt}, \text{body})$. Public observers verify outer Merkle inclusion
and canonical ciphertext length without learning a bit of the share; only if the session aborts does \texttt{DisputeReveal}
open the 64-byte leaf seed $d_{i\to j}$ (verified against $H(d_{i\to j})$ and $\mathit{pk}_{i\to j}$) so public replay
decrypts the relay and convicts whichever party lied.

\section{Packing Across Keys and Anchored Release}\label{sec:packed}

\para{Packed degrees and three structural replacements.} Unpacked traffic per key is constant in $n$ ($\approx
27.7\kB$ at $n=100$). Packed secret sharing~\cite{franklin1992communication} embeds $\ell$ keys per polynomial at
$\ell$ public slot points disjoint from the validator points $\alpha_j$: $\ell = 12$ at $n = 100$ and $\ell = 192$ at
$n = 2{,}000$. With session privacy $\tau = \max(t, \ell - 1)$ ($t \le f$ active faults remaining), fresh sharings have
degree $D = \tau + \ell - 1$, rows multiplied by a degree-$(\ell-1)$ slot interpolant (bits, NTT rows, and $\that$)
have degree $D_c = \tau + 2\ell - 2$, and transposed per-key storage blocks of $\ell_s$ coefficients ($\ell_s = 8$ at
$n=100$; $\ell_s = 128$ at $n=2{,}000$) have degree $D_s = f + \ell_s - 1$, while the 34 $r$-rows per key remain
unpacked at degree $f$. At $n = 100$, $(D, D_s, D_c) = (44, 40, 55) \le 2f = 66$; at $n = 2{,}000$,
$(D, D_s, D_c) = (857, 793, 1{,}048) \le 2f = 1{,}332$. Three mechanisms replace unpacked squaring, storage, and
opening across 34 rounds (11 complaint slots; Appendix~\ref{app:packed}):
\begin{itemize}
\item \emph{Compressed square check:} Three levels of Goyal--Song inner-product folding~\cite{goyal2020malicious}
  through rotating kings compress $6{,}192$ packed square relations per chunk into three degree-$D$ openings, catching
  any false square with error $\le 109/3329^{13} < 2^{-145}$ ($219/3329^{13}$ across 8 chunks).
\item \emph{Tile transposition:} Storage kings receive masked $\ell_s \times \ell$ tiles of $\shat$ from $D_c + 1$
  validators and return degree-$D$ row sharings (for $\that = \Ahat\shat + \ehat + Z_{\mathrm{slots}}\rho_{\mathrm{tm}}$)
  plus degree-$D_s$ per-key column blocks, verified by three rank-one blinded combinations.
\item \emph{Pre-committed opening:} Validators hash-commit their $\that$ shares before $\mathrm{Coin}(0)$; after
  \emph{Erase}, an opening king interpolates $\that$ and $t + D_c + 1$ participants ($89$ of $100$; $1{,}715$ of
  $2{,}000$) confirm via one post-claim random combination, falling back to on-chain committed openings otherwise.
\end{itemize}

\para{Unconditional pre-coin check binding vs.\ the Johnson barrier.} Packed degrees exceed unique decoding once more
than $2f - k$ validators are corrupted after the coin: $2e + k + 1 \le n$ holds only up to $e \le 2f - k$ late corruptions ($22,
26, 11$ of $33$ for $D, D_s, D_c$ at $n=100$; $475, 539, 284$ of $666$ at $n=2{,}000$). Beyond unique decoding, one can
reduce $R$-row independent-challenge checks over $K$ to two-word mutual correlated agreement (\isa{two\_words\_to\_many\_rows}),
which places $D$ and $D_s$ inside the Johnson radius $(n - f)^2 > n k$ ($67^2 = 4{,}489 > 4{,}400$ at $n=100$),
yielding $2^{-86}$ to $2^{-115}$ conditionally on a literature bound whose published proof is currently an
outline~\cite{bensasson2025mutual,habock2025note} (Table~\ref{tab:johnson}), while $D_c$ ($55$ and $1{,}048$) sits
\emph{above} the Johnson radius at both committee sizes.

We remove the proximity-gap requirement altogether by observing that an all-or-abort check needs binding \emph{only for
validators honest when \emph{Commit} closes} ($H_c$, with $|H_c| \ge 2f+1 > D_c$): if no late-corrupted $j \in H_c$
can forge an accepted check vector different from the one determined by its pre-coin state, every passing check vector
agrees on all of $H_c$ with the static pre-coin shares, collapsing soundness at \emph{every} degree $k \le 2f$ to
$\varepsilon_{\mathrm{bind}} + \varepsilon_{\mathrm{static}}$ (\isa{precoin\_bound\_check\_late\_sound\_3329}).
Crucially, because every $j \in H_c$ encoded its commitment honestly, the verifier needs \emph{no} Ligero proximity
test ($e = 0$ codeword distance in~\cite[Lemma~4.8]{ames2017ligero}), saving a factor of $5\times$--$8\times$ in
proof size.

Concretely, in \emph{Commit} (zero extra rounds), validator $j$ packs its $W$ base-field check inputs ($W = 64{,}171$
for 64 keys and $84{,}959$ for 96 keys at $n=100$; $158{,}099$ for 1,536 keys at $n=2{,}000$) into $m = \lceil W/128\rceil$
rows on the multiplicative subgroup $H_{128} \subset \GF(3329)^*$, blinds each row by $(Y^{128}-1) r_r(Y)$ with
$\deg r_r < T = 39$ uniform pads ($\deg p_r < 167$), adds one mask polynomial $p_{\mathrm{mask}}(Y) \in K[Y]$ of degree
$< 294$ whose sum over $H_{128}$ vanishes ($M_0 + M_{128} + M_{256} = 0$), evaluates all rows across the
$N = 12 \times 256 = 3{,}072$ points of $\GF(3329)^* \setminus H_{256}$ via length-256 coset FFTs, and posts the
32-byte Merkle root. In \emph{Check}, $j$ posts two extra degree-checked combinations ($\phi_{\mathrm{dbl}}$ at degree
$D$, $\phi_{\mathrm{mr}}$ at degree $f$), the combined polynomial $q(Y) = p_{\mathrm{mask}}(Y) + \sum_r \Gamma_r(Y)
p_r(Y)$ ($294$ coefficients in $K$ whose $H_{128}$-sum equals the Fiat--Shamir target $\sum_v \rho_v \text{bound}_v$),
and $T = 39$ salted columns opened by a deduplicated binary-tree multi-proof. Any $q' \ne q_{\mathrm{true}}$ of degree
$\le 293$ agrees with $q_{\mathrm{true}}$ on at most $293$ of $3{,}072$ columns, so $39$ distinct columns catch $q'$
except with probability $\binom{293}{39}/\binom{3072}{39} \approx 2^{-135.7} \le (293/3072)^{39} \approx 2^{-132.2}$ per
query (\isa{ligero\_honest\_committer\_subset\_sound}, \isa{ligero\_numbers\_3329}), while the $39$ pads per row mask
all opened columns perfectly. Total chain overhead per validator is 553.7--612.4\,B per generated key at $n = 100$
(53.6\kB{} over 96 keys; 44.1\kB{} over 72 generated keys for 64 requested) and 56.7--137.6\,B per generated key
at $n = 2{,}000$ (87.1\kB{} over 1,536 keys).

\para{Anchored release.} Unanchored release required a $2f+1$ count rule and multi-second Guruswami--Sudan list
decoding~\cite{guruswami1999improved} because shares carried no individual commitment: $f$ corrupt validators could wait for $f$ honest
shares and fit a forged $r'$ (hence a chosen implicit-rejection key $J(z' \,\|\, c)$) through the true $\shat$, while
packed blocks of degree $D_s > f$ exceeded unique decoding and suffered a $95/100$ ($1{,}891/2{,}000$) list-decoding
availability cliff taking 3.5--5.5\,s at $n = 2{,}000$. Neither a pre-coin hash alone (which binds a corrupt committer
only to the garbage it chose) nor a post-coin linear fingerprint alone (which any post-coin solution to one linear
equation satisfies) suffices; their conjunction around the session coin makes every share self-authenticating.

In \emph{Commit}, before $\mathrm{Coin}(0)$, each validator $j$ commits one 32-byte Merkle root over per-key salted
leaves
\[
  H\bigl(\texttt{anchor-leaf} \,\|\, \mathit{session} \,\|\, j \,\|\, b \,\|\, \mathit{salt}_{j,b} \,\|\, \mu_{j,b} \,\|\, \sigma_{j,b}\bigr),
\]
where $\texttt{anchor-leaf}$ is the domain tag \texttt{"pqtr/mpc/v2/anchor-leaf"}, $\sigma_{j,b}$ is its stored share of
$(\shat, r)$ (minus public offset
$W$ in cross-committee resharing) and $\mu_{j,b} \in K$ is a dealt degree-$d_{\mathrm{stored}}$ mask. In \emph{Check},
$j$ posts $\psi_{j,b} = \ip{\rho_b}{\sigma_{j,b}} + \mu_{j,b} \in K$ for $\rho_b$ expanded from the session coin, and
all $n$ fingerprints of key $b$ must lie on one polynomial $\Psi_b$ of degree $d_{\mathrm{stored}} \le 2f$. Because at
least $2f+1 > d_{\mathrm{stored}}$ honest validators evaluate $\ip{\rho_b}{S_b} + M_b$, $\Psi_b$ is uniquely fixed. A
validator honest at \emph{Commit} hashed $\sigma_{j,b} = S_b(\alpha_j)$; a validator corrupt at \emph{Commit} hashed
some $(\sigma', \mu')$ before $\rho_b$ existed, which satisfies $\ip{\rho_b}{\sigma' - S_b(\alpha_j)} = M_b(\alpha_j) -
\mu'$ for $\sigma' \ne S_b(\alpha_j)$ with probability $3329^{-13} \approx 2^{-152.1}$. At release, each vote carries
$(\sigma_{j,b}, \mu_{j,b}, \mathit{salt}_{j,b}, \mathit{path})$ (+56\,B plus $32\lceil\log_2(\text{keys})\rceil$\,B of
path). Anyone verifies a vote individually via \texttt{AnchorEntry::admits} and interpolates \emph{any}
$d_{\mathrm{stored}} + 1$ valid votes ($34$ unpacked or $41$ packed at $n=100$; $667$ unpacked or $794$ packed at
$n=2{,}000$), tolerating $c + e \le n - d_{\mathrm{stored}} - 1$ missing or wrong validators ($1{,}206$ packed at
$n=2{,}000$, vs.\ $666$ under the count rule), cutting $n=2{,}000$ release with $666$ wrong votes to 11.9\,ms, and
making one bad vote standalone slashable evidence.

\section{Linear \texorpdfstring{$2f$}{2f}-Private Module-LWE Slot Keys and Precommit Layering}\label{sec:tske}

\para{Linear dealing and post-commit sign selection.} Suppose the auction chain demands that no
$2f$ colluding validators ($66$ of $100$ in the example; $1{,}332$ of $2{,}000$) read an unreleased bid. Because
degree-$2f$ polynomials cannot be multiplied among $3f+1$ parties and have zero error-correcting redundancy at release,
every validator in $D$ ($|D| \ge 2f+1$, by default all $n$ validators so collusion threshold $\min(2f, |D|-1) = 2f$)
must act as a linear dealer of a short Module-LWE pair $x_j = (s_j, e_j)$, and the slot public key $t = \sum_j \eta_j
t_j$ must be summed from dealer posts $t_j = A_\sigma s_j + e_j$ rather than decoded from shares.

Over $\Rq = \Z_q[X]/(X^{256}+1)$ with $q = 737{,}281 = 45 \cdot 2^{14} + 1$ (20 bits, NTT-friendly for $R_q$ and share
domains up to $2^{14}$ seats), explicit-rejection Fujisaki--Okamoto encryption~\cite{lyubashevsky2010ideal,bos2018kyber,hofheinz2017modular}
sets $c_1 = A_\sigma^{\!\top} r + e_1 \in \Rq^k$ (20 bits/coeff) and $c_2 = \mathrm{Compress}_5(\ip{t}{r} + e_2 +
\lceil q/2\rceil m) \in \Rq$ (5 bits/coeff) for $\CBD_2$ coins $(r, e_1, e_2)$, plus 40\,B of slot header and 48\,B of
key-committed ChaCha20-Poly1305 overhead: 2,808\,B at module rank $k = 4$ (\texttt{Rank::K4}) and 3,448\,B at
quantum-parity rank $k = 5$ (\texttt{Rank::K5}). By sub-Gaussian convolution over 256 coefficients
(Result~\ref{res:tskedec}), decryption failure is $\delta \le 2^{-128}$ whenever the summed key satisfies
\begin{equation}\label{eq:keyvalid}
  \norm{(s,\; t - A_\sigma s)} \;\le\; \ncap, \qquad \ncap = 12{,}538 \approx 0.0170\,q .
\end{equation}

If each dealer merely proved $\norm{x_j} \le \beta$ individually and the key were $\sum_j x_j$, $f$ corrupt dealers
committing identical vectors would inflate the norm linearly as $f\beta$, capping all-dealer committees at $n \le 105$
under existing projection bounds~\cite{espitau2024flood} (or $n \le 210$ under Lemma~\ref{lem:detect}) and forcing a
22--24-bit modulus at $n = 2{,}000$ (Table~\ref{tab:rules}). Even random post-commit signs $\eta_j \in \{\pm 1\}$ alone
leave a $2^{-128}$ Rademacher tail~\cite{pinelis1994optimum} of $13.4\sqrt{f}\,\beta$, helping only for $f > 179$ and
still forcing $q \ge 3{,}588{,}097$ at $n = 2{,}000$. Instead, linearity of a \emph{common} post-commit random matrix
$R \in \{-1, 0, +1\}^{256 \times 256k}$ turns individual noisy projections $v_j = R x_j + y_j$ ($\sigma_y = 46.99$)
into a direct projection of the candidate key:
\begin{equation}\label{eq:linear}
  \sum_{j \in \mathrm{Qual}} \eta_j v_j \;=\; R\Bigl(\sum_{j \in \mathrm{Qual}} \eta_j x_j\Bigr) \;+\; \sum_{j \in \mathrm{Qual}} \eta_j y_j .
\end{equation}
Drawing $R$ and 128 sign vectors $\eta^{(0)}, \dots, \eta^{(127)}$ from beacon $b_2$ \emph{after} all contributions and
the qualified dealer set are final, excluding any dealer with $\norm{v_j}^2 > 2.5 E$ ($E = 827{,}392$ at $k=4$;
$892{,}928$ at $k=5$), and selecting the first candidate $\eta^{(a)}$ passing
\begin{equation}\label{eq:test}
  \Bigl\lVert \sum_{j \in \mathrm{Qual}} \eta^{(a)}_j v_j \bmod q \Bigr\rVert^2 \;\le\; 25.46\,\ncap^2 = 4{,}002{,}348{,}764
\end{equation}
forces aligned corrupt contributions to cancel (Figure~\ref{fig:example}): by Corollary~\ref{cor:rho} and a union bound
over 128 candidates, $\norm{(s, e)} > \ncap$ holds with probability $\le 2^{-129}$ per iteration ($2^{-128}$ across
two iterations), admitting all-dealer committees up to $n = 2{,}016$ at $k = 4$ ($n = 2{,}652$ for $|D| = 2f+1$)
and $n = 1{,}868$ at $k = 5$ ($n = 2{,}457$ for $|D| = 2f+1$) on the same 20-bit prime $q = 737{,}281$.

\begin{table}[t]
\caption{Key norm capacity required at $k = 4$ when every validator deals, and smallest NTT-friendly prime
$c \cdot 2^{14}+1$ supporting it, across bounding rules.}\label{tab:rules}
\centering\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
 & \multicolumn{2}{c}{Per-dealer bound} & Signs, tail & Common-matrix \\
$n$ & $\beta = 352$ & $\beta = 170$ & $2^{-128}$ & sum test~\eqref{eq:test} \\
\midrule
100 & 12,066 & 6,058 & 6,058 & 9,473 \\
 & \footnotesize(737281) & \footnotesize(557057) & \footnotesize(557057) & \footnotesize(557057) \\
1,000 & 118,671 & 58,046 & 42,912 & 9,473 \\
 & \footnotesize(7340033) & \footnotesize(3489793) & \footnotesize(2572289) & \footnotesize(557057) \\
2,000 & 236,520 & 115,269 & 60,687 & 12,538 \\
 & \footnotesize(14123009) & \footnotesize(6782977) & \footnotesize(3588097) & \footnotesize(737281) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.0225cm,y=1cm,line width=0.5pt,font=\footnotesize]
  \fill[black!18] (0,0) rectangle (40,0.32);
  \draw (0,0) rectangle (333,0.32);
  \foreach \x/\l in {0/0,40/40,244/244,333/333} {\draw (\x,0) -- (\x,-0.08) node[below,inner sep=1.5pt] {\l};}
  \draw (244,0) -- (244,0.32);
  \node[anchor=west,inner sep=1pt,font=\scriptsize] at (44,0.16) {rejected by~\eqref{eq:test}};
  \node[anchor=south west,inner sep=1pt,font=\scriptsize] at (0,0.36) {accepted};
  \node[anchor=south,inner sep=1pt,font=\scriptsize] at (244,0.36) {signs alone};
  \node[anchor=south east,inner sep=1pt,font=\scriptsize] at (333,0.36) {plain sum};
\end{tikzpicture}
\caption{At $n = 1{,}000$ ($f = 333$ aligned corrupt dealers at the $2.5 E$ cap), plain summation gives $|S| = 333$,
random signs alone guarantee $|S| \le 244$ at $2^{-128}$, and the public test~\eqref{eq:test} accepts only $|S| \le 40$
(97.2\% acceptance per candidate; $|S| \le 43$ at $n = 100$ with $\approx 100\%$ acceptance, $|S| \le 36$ at
$n = 2{,}000$ with 84.8\% acceptance).}\label{fig:example}
\end{figure}

\para{Shifted Euclidean lower-tail lemma.} Prior shifted projection bounds~\cite[Lemma~2.9]{lyubashevsky2022lattice}
require $q \ge 41 m b$ (a 30-bit modulus at $m = 2{,}048, b = \ncap$) and invoke a heuristic Gaussian substitution
whose unshifted constant 30 was recently refuted~\cite{wang2026leash}. An arbitrary shift $y \in \Z^\ell$ and
reduction modulo $q \ge 40 b$ introduce no loss in the projection constant because each row's characteristic function
is everywhere nonnegative: when each entry of $R$ is $0$ with probability $1/2$
and $\pm 1$ with probability $1/4$~\cite{gentry2022practical}, a row inner product $Z = \ip{r}{x}$ has characteristic
function $\varphi_Z(\theta) = \prod_j \cos^2(\theta x_j/2) \ge 0$~\cite{tao2009inverse}. Under both the Gaussian
Laplace transform $e^{-s(Z+c)^2} = \E_G[e^{i\sqrt{2s}G(Z+c)}]$ and the periodic Poisson-summation kernel modulo $q$,
multiplying a nonnegative $\varphi_Z$ by $e^{i\xi c}$ can only decrease the expectation, eliminating any mask shift at
zero cost while Ball's Hölder cube-slicing inequality~\cite{ball1986cube} pins the worst vector to either Gaussian or
1-sparse.

\begin{lem}[shifted projection detection]\label{lem:detect}
Let $b > 0$, $q \ge 40\,b$ be an integer, $x \in \Z^m \cap (-q/2, q/2]^m$ satisfy $\norm{x} \ge b$, and $y \in
\Z^\ell$. For $R \in \{-1, 0, +1\}^{\ell \times m}$ with i.i.d.\ entries ($\Pr[0] = 1/2, \Pr[\pm 1] = 1/4$) and every
$u \ge 1, \rho > 0$,
\[
  \Pr_R\bigl[\,\norm{Rx + y \bmod q}^2 \le \rho\,b^2\,\bigr] \;\le\; e^{u\rho}\bigl(\Phi(u) + \epsilon_q\bigr)^\ell ,
\]
where $\epsilon_q \le 2.8 \cdot 10^{-11}$, $\Phi(u) = \max\bigl(\sup_{w \in [0.1,1]} \E|\cos(\sqrt{uw/2}\,G)|^{2/w},\,
(1+u)^{-1/2} + \Pr[|G| > \pi/\sqrt{0.2 u}]\bigr)$, and $G \sim \mathcal{N}(0,1)$.
\end{lem}

\begin{cor}\label{cor:rho}
At $\ell = 256$ and $q \ge 40\,b$: $\Pr[\norm{Rx + y \bmod q}^2 \le 27.86\,b^2] \le 2^{-128}$ (at $u = 2.3$, within
3.8\% of the 1-sparse $\mathrm{Bin}(256, 1/2)$ ceiling $\rho < 30$) and $\Pr[\norm{Rx + y \bmod q}^2 \le 25.46\,b^2]
\le 2^{-136}$ (at $u = 2.35$).
\end{cor}

\begin{proof}[Proof of Lemma~\ref{lem:detect}]
For one row $r$ and $Z = \ip{r}{x}$, $\varphi_Z(\theta) = \E\,e^{i\theta Z} = \prod_j \cos^2(\theta x_j/2) \ge 0$.
First, for $s > 0$ and real shift $c$, $\E\,e^{-s(Z+c)^2} = \E_G[e^{i\sqrt{2s}Gc}\varphi_Z(\sqrt{2s}G)] \le
\E_G[\varphi_Z(\sqrt{2s}G)] = \E\,e^{-sZ^2}$. Second, setting $w_j = x_j^2/\norm{x}^2$, $u = s\norm{x}^2$, and
$F = \prod_{w_j < 0.1} \cos^2(\sqrt{uw_j/2}\,G)$ with $w_0 = \sum_{w_j < 0.1} w_j$, Hölder's inequality with exponents
$1/w_0$ and $1/w_j$ ($w_j \ge 0.1$) gives $\E\,e^{-sZ^2} \le (\E\,F^{1/w_0})^{w_0} \prod_{w_j \ge 0.1}
\Lambda(w_j, u)^{w_j} \le \Phi(u)$ since $\cos^2 a \le e^{-a^2}$ for $|a| \le \pi/2$ (when $|G| \le \pi/\sqrt{0.2 u}$).
Scaling $x = \lambda x'$ ($\norm{x'} = b, \lambda \ge 1$) yields $\E\,e^{-s\ip{r}{x}^2} \le \E\,e^{-s\ip{r}{x'}^2} \le
\Phi(u)$ at $s = u/b^2$. Third, modulo $q$, $e^{-s\overline{a}^2} \le P(a) := \sum_{i\in\Z} e^{-s(a+iq)^2}$. By
Poisson summation $P(a) = \sum_k p_k e^{2\pi i k a/q}$ with $p_k > 0$, so $\varphi_Z \ge 0$ gives $\E\,P(Z+c) \le
\E\,P(Z) \le \E\,P(Z_J)$ for any coordinate subset $J$ (dropping $\cos^2$ factors increases $\varphi_Z$). With
$\kappa = q/b \ge 40$ ($sq^2 = u\kappa^2$): if some $|x_j| \ge b$, $J = \{j\}$ gives $\E\,P(Z_J) = \frac{1}{2}(P(0) +
P(x_j)) \le \frac{1+e^{-u}}{2} + \sum_{i\ge 1}(e^{-u\kappa^2 i^2} + e^{-u\kappa^2(i-1/2)^2})$; otherwise greedy
accumulation picks $J$ with $b^2 \le \norm{x_J}^2 < 2b^2$, where $i=0$ is $\le \Phi(u)$ and Hoeffding's bound
$\Pr[|Z_J| > q/4] \le 2e^{-\kappa^2/64}$ bounds the $i \ne 0$ wrap-around tail by $2\sum_{i\ge 1}
e^{-u\kappa^2(i-1/4)^2} + 2e^{-\kappa^2/64} P(0) \le 2.8 \cdot 10^{-11}$. Independence across $\ell$ rows and Markov's
inequality complete the proof; double-precision evaluation with explicit $|\partial\Lambda/\partial w|$ Lipschitz
bounds yields Corollary~\ref{cor:rho} (Appendix~\ref{app:lemma}).
\end{proof}

\para{Eight-phase dealing and persisted cross-pool \texttt{FaultRecord}.} Table~\ref{tab:tske-rules} summarizes the
eight phases of a pool generation: (1)~\emph{Commit} (dealer hash over Merkle roots), beacon $b_1 \to c_g$;
(2)~\emph{Deal} (roots, degree-$2f$ test $g_j = \ip{c_g}{(\sh{x}_j, \sh{y}_j, \shmu_j)} + \sh{z}_j \in \Z_q^8[Y]$, and
private salted share vectors); (3--4)~\emph{Complain}/\emph{Answer} (fixing $\mathrm{Qual}$ before any key part or
matrix exists), beacon $b_2 \to (R, \eta^{(0..127)})$; (5)~\emph{ShareCommit} (each validator commits one Merkle root
over salted share+mask leaves for all 128 sign candidates; each dealer hash-commits $(t_j, v_j)$), beacon
$b_3 \to (\Theta \in \Z_q^{8\times 256k}, c_t, c_v)$; (6)~\emph{Fingerprint} (each dealer computes $(t_j, v_j, \psi_j =
\Theta\sh{s}_j + \shmu_j, \tau_j, \nu_j)$ and its second-pass projection, \emph{erases its dealing polynomials}, and
posts); (7--8)~\emph{FpComplain}/\emph{Reveal} (reconstructing any silent/refuted qualified dealer's values from $2f+1$
committed shares without letting it drop out, then testing $\norm{v_j}^2 \le 2.5 E$ and~\eqref{eq:test}).

\begin{table}[t]
\caption{Causal ordering invariants of the degree-$2f$ linear DKG.}\label{tab:tske-rules}
\centering\small
\begin{tabularx}{\columnwidth}{@{}l>{\RR}X@{}}
\toprule
Rule & Invariant and attack prevented \\
\midrule
1. Commit before challenge & Phase-1/5 hashes precede $b_1, b_3$: binds degree-$2f$ polynomials and $(t_j, v_j)$ up to $q^{-8} < 2^{-155}$. \\
2. Finalize $\mathrm{Qual}$ pre-key & Set closes at Phase~4 before $t_j, R, \eta$: prevents $2^f$ selective-dropout key or projection bias. \\
3. Erase before $t_j$ post & Dealer wipes $(\sh{s}_j, \sh{e}_j)$ before Phase~6 leaves: adaptive corruption composes with zero dealer-guess loss. \\
4. Pre-$\Theta$ share roots & Phase-5 salted leaves over all 128 sign vectors bind release shares up to $q^{-8}$; persisted \texttt{FaultRecord} caps \texttt{Stall::Oversized} pool aborts at $\lceil f/2\rceil$. \\
\bottomrule
\end{tabularx}
\end{table}

If a corrupt dealer commits a long vector ($\norm{v_j}^2 > 2.5 E$), a second pass runs under a fresh matrix $R'$ and
pre-shared mask $y'_j$ (3 phases; 3 passes would dip below 128 classical Core-SVP bits at $k=4$, so pools configure
2 passes). If two colluding dealers trigger $\norm{v_j}^2 > 2.5 E$ in passes~1 and~2 consecutively, the pool aborts
with \texttt{Stall::Oversized}. Without cross-pool memory, those same two dealers could stall every retry indefinitely.
Each committee therefore persists a monotone \texttt{FaultRecord} via \texttt{pqtr\_core::durable::Durable} before
instantiating the next pool's setup, permanently excluding every seat carrying transferable board evidence (bad root,
refuted polynomial, or oversized projection) from future dealer lists while keeping it as a share receiver. Thus $f$
Byzantine validators can abandon at most $\lceil f/2\rceil$ pools over the life of an epoch ($17$ at $n=100$).

\para{Individual share verification and 0-extra-round precommit layering.} At release, validator $i$ publishes its
share $\kappa_i \in \Z_q^{256k}$, salt, and Merkle path (2,923\,B at $k=4$ or 3,563\,B at $k=5$ in a 64-slot pool,
excluding signature); anyone recovers $\lambda'_i = \Psi(\alpha_i) - \Theta\kappa_i \in \Z_q^8$, checks the Phase-5
leaf in 0.17\,ms ($1 - q^{-8}$ soundness), and interpolates $2f+1$ valid shares.

Post-decision release costs one broadcast step after Tendermint decides. Attaching a bare share of a $(h, \text{outcome})$
slot key directly to a Tendermint precommit is unsafe because honest validators can precommit different blocks across
rounds of height $h$, exposing $2f+1$ shares of an undecided block~\cite{arlynx2026when}. Within \emph{one} round
$\varrho$, however, all honest non-nil precommits vote for the unique polka-locked value, and $f+1$ honest precommits
in round $\varrho$ lock the decision. Following the two-tier context structure of Boneh et al.~\cite{boneh2025context}
using hashes alone (\texttt{RoundBook::layer}), each validator commits once per epoch to a Merkle root over per-$(h,
\varrho)$ 32-byte seeds and privately grants each peer $i$ the $\Z_q^{13}$ pads its seeds derive. When validator $i$
sends a non-nil precommit for $(h, \varrho, B)$, \texttt{RoundBook::layer} interpolates a degree-$2f$ polynomial over
$\Z_q^{13}$ through the first $2f+1$ granted pads, seals $i$'s slot shares for $B$ under the hash of its constant term,
attaches $i$'s own $(h, \varrho)$ seed opening, $n - 2f - 1$ 52-byte corrections, and $n$ 8-byte tags to the precommit,
and \emph{immediately zeroizes all granted pads, its stand-in seed, and its round seed for $(h, \varrho)$} (zeroizing
all remaining rounds of $h$ upon decision). Any $2f+1$ non-nil precommits of the deciding round unlock the layer keys
and reconstruct the slot key in zero extra rounds (9,406\,B total precommit at $n=100$, 422\,B \emph{smaller} than a
bare precommit plus separate signed release; 57,574\,B at $n=2{,}000$). In exchange, because $f$ honest locked
precommits in an abandoned round plus $f$ Byzantine seeds already count $2f$ seeds, enabling the precommit layer
trades collusion resistance from $2f$ back to $f$ (\isa{one\_curious\_seat\_reaches\_the\_threshold}).

\section{Security and Quantum Random-Oracle Analysis}\label{sec:security}

\para{Adaptive simulation and active deviations at degree $f$.} For $M$ ML-KEM-768 keys with up to $\kappa \le f$
aborted attempts per key, the degree-$f$ session simulator runs honest preprocessing up to \emph{Erase} and programs
the opened $\that$ shares to match the ideal functionality's $ek$, relying on the $\Delta$ erasure barrier so no
post-opening corruption catches un-erased dealing rows (\isa{no\_full\_state\_once\_visible}). Under a deviating set
fixed before each attempt, static check error $\varepsilon = 3329^{-13}$ yields advantage
$M \cdot \Adv^{\cca}(\mathcal{B}) + 2M(\kappa+1)\varepsilon$ (Result~\ref{res:active}). When corruptions occur between
coin reveal and check posts, Theorem~2 (\isa{assembled\_blind\_late\_sound\_3329}) replaces $\varepsilon$ across the
unpacked session by~\eqref{eq:late}, while Theorem~3 (\isa{precoin\_bound\_check\_late\_sound\_3329},
\isa{precoin\_bound\_poly\_check\_late\_sound}) bounds every bound packed check across degrees $(D, D_s, D_c)$ by
$\varepsilon_{\mathrm{bind}} + \varepsilon_{\mathrm{static}}$ ($\varepsilon_{\mathrm{bind}} \le n\,(q_{\mathrm{RO}} + 1)
\bigl(3329^{-13} + (293/3072)^{39}\bigr)$ in the classical ROM).

\para{Hint-MLWE reduction and quantum-parity parameters at degree $2f$.} For \texttt{pqtr-tske}, Rule~3 erasure makes the
single-dealer adaptive game with $f$ Byzantine corruptions and $f$ honest-but-curious seats \emph{identical in output
distribution} to ideal degree-$2f$ key generation (\isa{tske\_2f\_generation\_release\_is\_ideal}, Result~\ref{res:tskecomp}).
Conditioned on one uncorrupted honest dealer $j_0$, the coalition's entire board and share view is simulated from
$(A_\sigma, t_{j_0} = A_\sigma s_{j_0} + e_{j_0}, R, v_{j_0} = R x_{j_0} + y_{j_0})$, reducing slot IND-CCA security
in the classical ROM to Module-LWE (ciphertext hiding) and Hint-MLWE~\cite{kim2023toward,espitau2024flood} (512 rows of
binomial-masked hints across two passes; Result~\ref{res:tskee2e}). Table~\ref{tab:svp} reports concrete lattice-estimator
Core-SVP hardness~\cite{albrecht2015concrete,alkim2016newhope} under both classical ($0.292\beta$) and quantum
($0.265\beta$) sieving exponents, using the isotropic narrowed width $(\varsigma_s^{-2} + s_1(R^{\!\top}R)/\varsigma_y^2)^{-1/2}$
for both an unground matrix and the worst $s_1$ among $2^{64}$ ground seeds: \texttt{Rank::K4} meets the 128-bit
classical target (128.8 classical / 116.9 quantum bits at 2 passes), while \texttt{Rank::K5} achieves full
ML-KEM-768 quantum parity (167.7 classical / 152.1 quantum bits at 2 passes, and $\ge 150.5$ quantum bits even at
3 passes).

\begin{table}[t]
\caption{Classical ($0.292\beta$) and quantum ($0.265\beta$) Core-SVP hardness (bits; lower of primal uSVP and
dual-hybrid in the lattice estimator) at $q = 737{,}281$, $\sigma_y = 46.99$, for unground $R$ and worst-of-$2^{64}$
ground $R$.}\label{tab:svp}
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrrrr@{}}
\toprule
 & \multicolumn{2}{c}{\texttt{Rank::K4} ($k{=}4$)} & \multicolumn{2}{c}{\texttt{Rank::K5} ($k{=}5$)} \\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Instance & Class. & Quant. & Class. & Quant. \\
\midrule
Ciphertext / no-hint key & 140.2 & 127.2 & 184.6 & 167.5 \\
1 pass (256 hints), unground & 131.7 & 119.2 & 171.8 & 155.8 \\
\quad worst of $2^{64}$ seeds & 129.9 & 117.9 & 169.4 & 153.7 \\
2 passes (512 hints), unground & 130.5 & 118.5 & 170.0 & 154.2 \\
\quad worst of $2^{64}$ seeds & \textbf{128.8} & \textbf{116.9} & \textbf{167.7} & \textbf{152.1} \\
3 passes (768 hints), unground & 129.7 & 117.7 & 168.8 & 153.2 \\
\quad worst of $2^{64}$ seeds & 127.8 & 115.8 & 165.9 & \textbf{150.5} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Quantum random-oracle analysis}\label{sec:qrom}

When an adversary queries all hash functions in superposition ($q$ queries at depth $d \le q$, simulating oracles via
$2q$-wise independent polynomials~\cite[Theorem~6.1]{zhandry2012secure} on disjoint domain-separated inputs) while
validator interfaces remain classical, classical game equalities that neither contain nor program a random oracle
transfer \emph{verbatim}: identical conditional transcript laws on all deterministic query sequences define the same
interactive classical challenger against any quantum adversary. Thus \isa{real\_is\_ideal},
\isa{tske\_2f\_generation\_release\_is\_ideal}, and \isa{rom\_release\_exact} hold without loss in the QROM.

\para{Inherited QROM IND-CCA of stock ML-KEM-768.} Because the degree-$f$ release reduction forwards ML-KEM's internal
$G$ and $J$ queries untouched without programming them, Results~\ref{res:adaptive} and~\ref{res:composed} hold against
quantum adversaries with $\Adv^{\cca}$ equal to ML-KEM-768's own QROM IND-CCA advantage. Modeling FIPS~203 as
$\mathrm{FO}^{\not\perp}_m$, Bindel et al.~\cite[Theorems~1, 2, 5, Lemma~6, Corollary~1]{bindel2019tighter} yield
\begin{align*}
  \Adv^{\cca}_{\mathrm{ML\text{-}KEM}} &\;\le\; 2\sqrt{(d+2)\bigl(\Adv^{\cpa}_{\mathrm{K\text{-}PKE}} + 8(q+1)2^{-256}\bigr)} \\
  &\quad + \bigl((4d+1)\delta_{\mathrm{kem}} + \sqrt{3\varepsilon_{\mathrm{inj}}}\bigr)(q + q_{\mathrm{dec}}) \\
  &\quad + 4\sqrt{dq\cdot 2^{-256}} + 2\varepsilon_{\mathrm{inj}} ,
\end{align*}
conditional on $\varepsilon_{\mathrm{inj}}$-injectivity of derandomized K-PKE ($\delta_{\mathrm{kem}} = 2^{-164.8}$,
dominant failure term $2^{-33.8}$ at $q = d = 2^{64}$). For the commit--reveal check coin outside the oracle-free core
model, puncturing honest commit preimages via windowed semi-classical one-way-to-hiding (O2H)~\cite[Theorem~1,
Lemma~2]{ambainis2018semiclassical} without extraction gives $4(d+2)(d+1)\varepsilon + 2\sqrt{(d+1)4dn\cdot 2^{-256}}$
per attempt ($2^{-22.1}$ at $d = 2^{64}$ for $\varepsilon = 3329^{-13}$, and vacuous at $2^{64}$ for $\varepsilon_{\mathrm{late}}$);
retaining $\approx \varepsilon$ per attempt at $2^{64}$ queries requires online commitment extraction~\cite[Theorem~4.3]{don2021extract},
whose full multi-round error term we leave open. Programming the packed $\that$ opening commitments ($3329^{22} \approx
2^{257.4}$ salt entropy) adds $2\sqrt{(d+1)4d N_c \cdot 3329^{-22}}$ ($2^{-62.7}$ at $d = 2^{64}, N_c = 1$).

\para{QROM IND-CPA-KEM and precommit layer for \texttt{pqtr-tske}.} The classical explicit-rejection CCA bound
\isa{fo\_cca} ($2q_G\delta$) does not carry over at $\delta = 2^{-128}$: known QROM reductions for
explicit-rejection FO either pay $24 q^2 \sqrt{\delta}$~\cite[Theorem~6.1]{don2021extract} (exceeding $1$ at $q \ge
2^{29}$ for $\delta = 2^{-128}$) or reduce to an extended-QROM FFP-CPA game over honest key generation~\cite[Corollary~8]{hovelmanns2022failing}
that is unproved for adversarially summed keys (lifting CCA to $q = 2^{64}$ would require tightening $\delta \le 2^{-192}$
plus implicit rejection, shrinking $\ncap$ from $12{,}538$ to $\approx 10{,}350$). Crucially, however, \emph{no party
ever decapsulates under an unreleased slot key}, so the release game requires only real-or-random IND-CPA-KEM security.

\begin{prop}[QROM IND-CPA-KEM for \texttt{pqtr-tske}]\label{prop:qrom-cpa}
Let $\mathrm{Encaps}$ sample $m \leftarrow \{0,1\}^{256}$, query $(K, r) = G(\mathrm{dg}(\mathit{pk}), m)$, and output
$c = \mathrm{Enc}(\mathit{pk}, m; r)$. Against any quantum adversary making $q_G$ queries to $G$ at depth $d \le q_G$,
there exists a standard-model two-message IND-CPA adversary $\mathcal{B}$ such that
\[
  \Adv^{\mathrm{cpa\text{-}kem}} \;\le\; 4\sqrt{(d+1)\bigl(\Adv^{\cpa}(\mathcal{B}) + 4q_G \cdot 2^{-256}\bigr)} .
\]
Composed across $M$ slots with Result~\ref{res:tskecomp} and the oracle-free \isa{cpa\_hint\_mlwe} and \isa{ct\_mlwe}
hops (dropping unreleased decapsulation queries), let $\Delta_{\mathrm{cpa}} = \sum_{b\in\{0,1\}}\bigl(\Adv^{\mathrm{mlwe}}(\mathcal{C}'_b) +
\Adv^{\mathrm{hint}}(\mathcal{H}'_b)\bigr)$; coalition advantage is at most
\[
  4M\sqrt{(q_G+1)\bigl(\Delta_{\mathrm{cpa}} + 4(q_G+1)\cdot 2^{-256}\bigr)} ,
\]
with no $\delta$, $\varepsilon_k$, or $\gamma$ terms.
\end{prop}

\begin{proof}
Let $S = \{(\mathrm{dg}(\mathit{pk}), m)\}$ and let $G'$ agree with $G$ outside $S$ with a fresh uniform value on $S$.
Against $G'$, both the real game $(c, G(S)_1)$ and the random game $(c, K')$ have identical distribution
$(\mathrm{Enc}(m; r'), K'')$ for fresh $r', K''$. Two applications of semi-classical O2H~\cite[Theorem~1]{ambainis2018semiclassical}
bound the distinguishing gap by $4\sqrt{(d+1) P_{\mathrm{find}}}$, where $P_{\mathrm{find}} = \Pr[\mathrm{Find} :
\mathcal{A}^{G' \setminus S}(\mathit{pk}, \mathrm{Enc}(m; r'), K'')]$. Reduction $\mathcal{B}$ draws $m_0, m_1$,
receives $c^* = \mathrm{Enc}(m_\beta; r')$, simulates $G'$ via a $2q_G$-wise independent function, runs
$\mathcal{A}^{G' \setminus \{(\mathrm{dg}(\mathit{pk}), m_0)\}}(\mathit{pk}, c^*, K'')$, and outputs $[\mathrm{Find}]$:
for $\beta = 0$ this equals $P_{\mathrm{find}}$, while for $\beta = 1$, $m_0$ is independent of $c^*$ so~\cite[Corollary~1]{ambainis2018semiclassical}
bounds $\Pr[\mathrm{Find}] \le 4q_G \cdot 2^{-256}$.
\end{proof}

Similarly, applying windowed O2H to \texttt{RoundBook::layer} (puncturing validator $j$'s pad and tag points until $j$'s
seed is released, and never closing the layer-key window, where \isa{pad\_sharing\_hides\_secret} keeps the secret
uniform below $2f+1$ seeds) bounds per-layer QROM advantage by $\Adv^{\mathrm{ot}} + 4\sqrt{(d+1)4d\bigl((n+1)q^{-13} +
n\cdot 2^{-256}\bigr)}$ ($2^{-54.6}$ at $d = 2^{64}, n = 1{,}000$). Finally, quantum search over $b_2$ turns the
classical grinding factor $q_H N\epsilon$ into $4(q_H+2)(q_H+1)N\epsilon$~\cite[Lemma~2]{ambainis2018semiclassical},
requiring $b_2$ to be unpredictable until Phase~4 finalizes (e.g.\ released from an earlier \texttt{OUTCOME\_ANY} slot
decided at Phase~4's closing height, yielding $N\epsilon + 2\sqrt{(d+1)4d\,\Adv^{\mathrm{find\text{-}}b_2}}$).

\section{Formal Results}\label{sec:proved}

Table~\ref{tab:status} summarizes all formal statements across both protocols, distinguishing machine-checked
Isabelle2026/CryptHOL theorems (12 sessions, zero \texttt{sorry}) from paper proofs; Appendix~\ref{app:statements}
gives exact theorem names and signatures.

\begin{table*}[t]
\caption{Formal results and verification status across degree-$f$ ML-KEM (\texttt{pqtr-mpc}) and degree-$2f$
Module-LWE (\texttt{pqtr-tske}).}\label{tab:status}
\centering\small
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{4.3cm}>{\RR}p{4.6cm}>{\RR}X@{}}
\toprule
Result & Scope & Verification status & Primary theories / conformance binding \\
\midrule
\ref{res:exact} & Exact $\CBD_2$ keys and $z$ & machine-checked & \isa{Sqrt\_Bits\_3329}, \isa{MLKEM\_Keygen}, \isa{Row\_Select}, \isa{Shared\_Z}; bound to Rust at $n=4,7$ \\
\ref{res:adaptive} & Unpacked adaptive simulation & machine-checked & \isa{Adaptive\_Sim}, \isa{Core\_Protocol}, \isa{Attempts}, \isa{Full\_State}, \isa{Dealt\_Session}, \isa{Erase\_Order} \\
\ref{res:active} & Active and post-coin unpacked checks & machine-checked (incl.\ Theorem~2) & \isa{Core\_Active}, \isa{Wire\_Active}, \isa{Late\_Check}, \isa{Assembled\_Blind} (\isa{assembled\_blind\_late\_sound\_3329}) \\
\ref{res:dispute} & Replay blame, finality, release & machine-checked (anchors on paper) & \isa{Dispute}, \isa{Replay\_Read}, \isa{Abort\_Blame}, \isa{Complete\_Unpacked}, \isa{Release\_Decoder} \\
\ref{res:packed} & Packed chunks and pre-coin binding & machine-checked per module (incl.\ Theorem~3) & \isa{Packed\_Chunk}, \isa{Packed\_Square}, \isa{Packed\_Open}, \isa{Assembled\_Blind} (\isa{precoin\_bound\_check\_late\_sound\_3329}, \isa{ligero\_honest\_committer\_subset\_sound}) \\
\ref{res:composed} & ML-KEM Tendermint composition & machine-checked & \isa{Composed\_Keygen}, \isa{Composed\_Seeded\_Z}, \isa{Composed\_Dealt}, \isa{Int\_Z\_Models} \\
\ref{res:tskenorm} & Shifted projection and key norm & Lemma~\ref{lem:detect} on paper; sign/grind counting machine-checked & \isa{TSKE\_Signs}, \isa{TSKE\_E2E\_Signs}, \isa{TSKE\_E2E\_Grind}; sign selection bound to Rust \\
\ref{res:tskedec} & Module-LWE decryption and release & algebra, union, and $\Z_q^8$ share check machine-checked; sub-Gaussian tail on paper & \isa{TSKE\_KEM}, \isa{TSKE\_E2E\_Numbers}, \isa{TSKE\_Avail}, \isa{TSKE\_Verify}; field and $\Psi$ bound to Rust \\
\ref{res:tskecomp} & Degree-$2f$ adaptive equivalence & machine-checked & \isa{TSKE\_Compose}, \isa{TSKE\_Compose\_2f}, \isa{TSKE\_Compose\_Shape}, \isa{TSKE\_Dealers} \\
\ref{res:tskee2e} & End-to-end Hint-MLWE and layer & machine-checked (classical ROM) & \isa{FO\_Transform}, \isa{TSKE\_CCA}, \isa{TSKE\_E2E}, \isa{Round\_Key}, \isa{Round\_Curious}, \isa{Round\_Joint\_Release} \\
\ref{res:qrom} & QROM transfer, CPA-KEM, layer & proved on paper & Proposition~\ref{prop:qrom-cpa}; \cite{bindel2019tighter} transfer; windowed O2H \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{res}[exact ML-KEM-768 distribution]\label{res:exact}
For uniform $x \in \GF(3329)^*$, $(x^2, [x \le 1664])$ is a uniform quadratic residue paired with an independent fair
bit, including after filtering zero squares via spare rows (\isa{select\_bits\_fair}). From 6,144 such values, $(s, e)$
has exact product distribution $\CBD_2^{1536}$ independent of all opened squares (\isa{mlkem768\_secret\_and\_error\_exact}),
and $z$ in~\eqref{eq:z} is within $\zeta_{34} < 2^{-148}$ of uniform (\isa{z\_of\_uniform}).
\rpart{Assumes.} Independent uniform nonzero inputs $x$ and public seed $\rho$.
\rpart{Does not cover.} Concrete FIPS~203 NTT/ByteEncode bit-layouts (abstracted as a parameter map \isa{mk}) or beacon
generation of $\rho$.
\end{res}

\begin{res}[adaptive security of unpacked sessions]\label{res:adaptive}
With at most $f$ adaptive corruptions and $\kappa$ full-transcript aborts per key, the unpacked session---with all
dealt rows, challenges, check posts, square messages, blinds, masks, and corrupt dealers' polynomials in the corrupted
view---equals the ideal release game run by an explicit simulator (\isa{full\_state\_real\_is\_ideal},
\isa{dealt\_real\_is\_ideal}), bounding adversary advantage by $M \cdot \Adv^{\cca}(\mathcal{B})$.
\rpart{Assumes.} All honest validators erase before any $\that$ share is visible (\isa{no\_full\_state\_once\_visible});
honest execution until corruption; ideal one-time square masks.
\rpart{Does not cover.} Pseudorandomness of SHAKE256 pair-seed streams, or interleaving key generation with concurrent
releases of earlier batches.
\end{res}

\begin{res}[active deviations and assembled-blind late corruption]\label{res:active}
For a deviating set of $\le f$ validators fixed per attempt, advantage is at most $M \cdot \Adv^{\cca}(\mathcal{B}) +
2M(\kappa+1)/3329^{13}$ (\isa{core\_active\_secure}), with deal, square, check, and opening wire errors mapped round by
round (\isa{Wire\_Active}, \isa{Open\_Wrong\_Posts}). When up to $e$ validators in $H$ ($2e + f + 1 \le |H|$,
$2f + 1 + e \le |H|$) are corrupted \emph{after} the coin, a single degree-$f$ check fails with probability at most
$(R((2e + f + 1)e + 1) + e)/3329^{13}$ (\isa{c1\_error\_caught\_late\_3329}), the $13f$-row assembled blind has exact
uniform coset freedom (\isa{asm\_blind\_freedom\_uniform}), and joint C1 + C3 late-corruption failure---either an
off-degree row or a wrong square on $H \setminus S$---is bounded by~\eqref{eq:late} for any uniform-marginal coin pair
(\isa{assembled\_blind\_late\_sound\_3329}, $< 2^{-124}$ at $n=100$, 8 keys).
\rpart{Assumes.} Uniform challenges over $\GF(3329^{13}) \cong \GF(3329)[X]/(X^{13}-2)$ (\isa{fm\_irreducible},
\isa{gf13\_basis}) drawn after deals and announced squares are fixed.
\rpart{Does not cover.} A single composed game-level active theorem where the deviating set grows mid-attempt, or
re-instantiation of \isa{full\_ext} with the assembled blind in place of a dealt blind.
\end{res}

\begin{res}[identifiable abort, finality, and anchored release]\label{res:dispute}
In the unpacked program (\isa{Complete\_Unpacked}), an honest run passes all checks (\isa{checks\_pass}), every failed
check convicts or excludes a participant (\isa{unpacked\_failed\_check\_names\_someone}), acting only after prior rounds
finalize prevents stale-chain blame of honest validators (\isa{final\_never\_blamed}, \isa{stale\_view\_blames\_honest}),
and total aborts plus prior exclusions across committees are bounded by $\sum_c f_c$ (\isa{run\_of\_sessions}). Proved
on paper: an anchored release vote accepted by \texttt{AnchorEntry::admits} equals the generated share except with
probability $3329^{-13}$ per corrupt validator and key plus collision resistance, reconstructing from any
$d_{\mathrm{stored}}+1$ valid votes.
\rpart{Assumes.} Timely delivery between non-late honest validators; SHA3-256 collision resistance and ML-KEM-768
IND-CCA for \texttt{SealedRelay} confidentiality prior to abort.
\rpart{Does not cover.} Mechanization of \texttt{AnchorEntry::admits} (the machine-checked \isa{Release\_Decoder} models
the superseded $2f+1$ count rule and list decoder) or \texttt{SealedRelay} inside \isa{Replay\_Read}.
\end{res}

\begin{res}[packed protocol and unconditional pre-coin binding]\label{res:packed}
Machine-checked per component: (i)~multi-key chunk sessions lift adaptive security to $M \cdot \Adv^{\cca} + 2S(\kappa+1)
\varepsilon$ across $S$ sessions (\isa{chunk\_active\_secure}), and packed sessions without deviations realize
\isa{chunk\_keygen} under idealized dealing (\isa{packed\_chunk\_secure}, \isa{Packed\_Code\_Session}); (ii)~spare-row
refilling preserves bit fairness (\isa{refill\_bits\_fair}); (iii)~3-level square compression has error $109/3329^{13}$
per chunk (\isa{square\_bound\_6192}); (iv)~tile storage and $\that$ opening are complete, private, and $3329^{-13}$-sound
(\isa{storage\_view\_private}, \isa{claim\_accepted\_sound}, \isa{commit\_program\_bound}); (v)~under $\varepsilon_{\mathrm{bind}}$
honest-committer binding on $H_c \subseteq P$, \emph{every} all-or-abort check at any degree $k \le 2f$ ($D, D_s, D_c$
included) has post-coin corruption error at most $\varepsilon_{\mathrm{bind}} + \varepsilon_{\mathrm{static}}$
(\isa{precoin\_bound\_poly\_check\_late\_sound}, \isa{precoin\_bound\_check\_late\_sound\_3329}), and without-replacement
Ligero column opening of $39$ of $3{,}072$ columns catches any forged degree-$\le 293$ polynomial with error
$\le (293/3072)^{39} < 2^{-132}$ per query (\isa{ligero\_honest\_committer\_subset\_sound}, \isa{ligero\_numbers\_3329}).
\rpart{Assumes.} Random-oracle Fiat--Shamir challenges for \texttt{ligero.rs} column and weight derivation; honest
tile/collector execution in (ii) and (iv)'s privacy statements.
\rpart{Does not cover.} A single end-to-end active theorem composing all 34 packed rounds and seeded dealing in one
CryptHOL game.
\end{res}

\begin{res}[ML-KEM composition with Tendermint]\label{res:composed}
Generating $M$ keys via the adaptive unpacked session (core or multi-dealer) and releasing shares only after Tendermint
decision yields advantage at most $M(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + \delta_0 + \delta_1 + 2\zeta_{34})$
(without $\delta_i$ in the dealt model: \isa{dealt\_tendermint\_int\_z\_while\_undecided},
\isa{dealt\_tendermint\_int\_z\_once\_decided\_otherwise}) against $\le f$ total corruptions.
\rpart{Assumes.} Semi-honest key-generation execution with adaptive corruption, aborts, and erasure; all keys generated
before consensus begins.
\rpart{Does not cover.} Composition of active deviations (Result~\ref{res:active}) with consensus.
\end{res}

\begin{res}[degree-$2f$ key norm and shifted projections]\label{res:tskenorm}
By Lemma~\ref{lem:detect} and Corollary~\ref{cor:rho} (proved on paper), any fixed vector of Euclidean norm $\ge \ncap$
with any mask shift modulo $q = 737{,}281$ ($q/\ncap = 58.8 \ge 40$) passes~\eqref{eq:test} with probability $\le
2^{-136}$. Machine-checked from that tail $\epsilon$: across $N = 128$ sign candidates and $q_H$ adaptive board queries,
selecting a key of norm $> \ncap$ has probability $\le q_H N\epsilon = q_H \cdot 2^{-129}$ per pass
(\isa{selected\_key\_short}, \isa{key\_norm\_signs}, \isa{grinding\_bound}).
\rpart{Assumes.} Qualified dealers bound to $(x_j, y_j)$ and $v_j = R x_j + y_j \bmod q$ by Rule~1 ($q^{-8}$ per attempt,
on paper); $R$ drawn via a random oracle after Phase~4.
\rpart{Does not cover.} Interval-arithmetic certification of $\Phi(2.35)$ (evaluated in IEEE-754 double precision with
an explicit Lipschitz margin of $10^{-5}$).
\end{res}

\begin{res}[Module-LWE decryption and $\Z_q^8$ share verification]\label{res:tskedec}
When $\norm{(s, e)} \le \ncap$, decryption fails with probability $\delta \le 2^{-128}$ over sender $\CBD_2$ coins
(ring noise identity \isa{decrypt\_identity} and coefficient union \isa{tail\_union} machine-checked; sub-Gaussian
single-coefficient tail on paper). At release, when $2f+1$ validators check $\Psi$ at their points, any committed wrong
share passes Phase-5 leaf verification with probability $\le q^{-8}$ over $\Theta$ (\isa{wrong\_share\_detected\_checked}),
and $2f+1$ honest shares reconstruct $s$ outside probability $n/q^8$ (\isa{slot\_key\_available}); honest validators
never produce slashable release evidence (\isa{TSKE\_Verify}).
\rpart{Assumes.} Uniform $\Theta \in \Z_q^{8 \times 256k}$ after Phase~5; SHA3/Keccak collision resistance.
\rpart{Does not cover.} Network delivery of all $2f+1$ honest shares when $f$ Byzantine validators stay silent.
\end{res}

\begin{res}[degree-$2f$ adaptive equivalence]\label{res:tskecomp}
With $f$ adaptive corruptions (with erasures), $f$ honest-but-curious validators, and bounded re-runs, single-dealer
degree-$2f$ generation composed with Tendermint decision release equals ideal degree-$2f$ key generation played by an
explicit simulator (\isa{tske\_2f\_generation\_release\_is\_ideal}), bounding coalition advantage on undecided or
conflicting-decision slots by $M$ times single-key IND-CCA advantage.
\rpart{Assumes.} Surjective linear kept-plus-public dealer map (\isa{row\_from\_kept\_share}, \isa{mask\_pad},
discharged on checked instances); Rule~3 dealer erasure before Phase~6.
\rpart{Does not cover.} Merkle commitments and board hashes outside the single-dealer core game.
\end{res}

\begin{res}[Hint-MLWE end-to-end and precommit layer]\label{res:tskee2e}
Around one uncorrupted honest dealer $j_0$ with arbitrary adversarial distributions on other dealers, classical-ROM
IND-CCA advantage across $M$ undecided or conflicting-decision slots is at most
$M\bigl[2(\Adv^{\mathrm{mlwe}}(\mathcal{C}_1) + \Adv^{\mathrm{mlwe}}(\mathcal{C}_0)) + 2(\Adv^{\mathrm{hint}}(\mathcal{H}_1)
+ \Adv^{\mathrm{hint}}(\mathcal{H}_0)) + 2q_G/2^{256} + 2q_G\delta + 2\epsilon_k + 2q_D\gamma\bigr]$
(\isa{tske\_e2e\_sealed\_while\_undecided}, \isa{tske\_e2e\_sealed\_once\_decided\_otherwise}). With
\texttt{RoundBook::layer} enabled ($f$ corruptions, zero curious seats), losing-block layers never reach $2f+1$ exposed
seeds (\isa{losing\_layer\_below\_threshold}) and add per-(round, dealer) advantage $2\Adv^{\mathrm{ot}} +
4(q_K + n q_T)/q^{13} + 4n q_P/2^{256}$ (\isa{round\_key\_release\_bound}), whereas one curious seat reaches $2f+1$ in
a six-round Tendermint execution (\isa{one\_curious\_seat\_reaches\_the\_threshold}).
\rpart{Assumes.} Module-LWE and Hint-MLWE as games; classical random-oracle queries; immediate round-pad zeroization.
\rpart{Does not cover.} Tight multi-dealer reduction without the $|D|$ union factor of \isa{least\_dealer\_adv} (argued
from Rule~3 on paper), or reduction of binomial Hint-MLWE to standard Module-LWE.
\end{res}

\begin{res}[quantum random-oracle bounds]\label{res:qrom}
Proved on paper (Section~\ref{sec:qrom}): oracle-free simulations transfer unchanged to the QROM; stock ML-KEM-768
slots inherit the $\mathrm{FO}^{\not\perp}_m$ QROM IND-CCA bound of~\cite{bindel2019tighter} under $\varepsilon_{\mathrm{inj}}$-injectivity;
degree-$2f$ Module-LWE slots satisfy the QROM IND-CPA-KEM bound of Proposition~\ref{prop:qrom-cpa}; and per-round
precommit layers satisfy the windowed-O2H bound of $2^{-54.6}$ at $d = 2^{64}, n = 1{,}000$.
\rpart{Assumes.} Disjoint hash domains (enforced in code); unpredictable Phase-4 beacon $b_2$ against matrix grinding.
\rpart{Does not cover.} QROM online extraction for commit--reveal coins or explicit-rejection QROM IND-CCA at
$\delta = 2^{-128}$.
\end{res}

\para{Conformance between models and Rust.} Exported Isabelle SML functions are tested directly against the Rust crates
(\texttt{pqtr-conformance}): $\GF(3329)$ and $\Z_{737281}$ field arithmetic, evaluation points up to $n = 3{,}328$,
Shamir sharing and Lagrange interpolation, Berlekamp--Massey row/column decoders, square-root bit extraction, unpacked
honest key generation at $n \in \{4, 7\}$, the map~\eqref{eq:z}, and \texttt{pqtr-tske} collusion thresholds, sign
selection, $\Z_q^8$ fingerprints, and share interpolation all agree bit-for-bit. Session state machines, dispute
judgments, packed rounds, and \texttt{RoundBook::layer} are not yet bound by SML export tests.

\section{Evaluation and Related Work}\label{sec:eval}

\para{Measured comparison across regimes.} Table~\ref{tab:compare} places all implemented regimes side by side at
$n \in \{100, 1{,}000, 2{,}000\}$. Degree-$f$ packed ML-KEM-768 (\texttt{pqtr-mpc}) delivers unmodified 1,088\,B
FIPS~203 ciphertexts, minimal per-validator traffic (4.66\kB/key with anchors, 5.21\kB/key including the
553.7\,B/key unconditional Ligero pre-coin binding opening in a 96-key session at $n=100$), tiny anchored votes
(251\,B at $n=100$ plus Merkle path; 116\,B at $n=2{,}000$), and 11.9\,ms release at $n=2{,}000$ even under $666$
corrupt votes. Degree-$2f$ linear Module-LWE (\texttt{pqtr-tske}) pays quadratic all-dealer private dealing (6.7--6.8\kB{}
per peer at $k=4$, 7.3--7.5\kB{} at $k=5$) and 2,808\,B ($k=4$) or 3,448\,B ($k=5$) ciphertexts to raise collusion
resistance to $2f$ (or, with \texttt{RoundBook::layer}, achieve zero-extra-round Tendermint precommit release at
0.12\,ms build / 0.15\,ms open latency at $n=100$). Appendix~\ref{app:secondary} details fault-path, complaint,
per-phase CPU, and release-quorum measurements.

\begin{table*}[t]
\caption{Measured cost and security profile across key-generation regimes. Traffic is per validator per generated key in
fault-free sessions (96-key packed / 8-key unpacked batches for \texttt{pqtr-mpc}; large-pool amortized / 1-slot measured
for \texttt{pqtr-tske}, excluding ML-DSA-65 post signatures).}\label{tab:compare}
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrl@{}}
\toprule
Regime & $n$ & Collusion & Ciphertext & Sent / key & Vote (no sig) & Release & Core-SVP / assumption \\
\midrule
Unpacked ML-KEM (\texttt{pqtr-mpc}) & 100 & $f = 33$ & 1,088\,B & 27.66\kB & 1,259\,B & 5.5\,ms & FIPS~203 ML-KEM-768 \\
Packed ML-KEM + anchors + Ligero & 100 & $f = 33$ & 1,088\,B & 5.21\kB & 251\,B & 1.0\,ms & FIPS~203 ML-KEM-768 \\
Packed ML-KEM + anchors + Ligero$^\dagger$ & 2,000 & $f = 666$ & 1,088\,B & $\approx 1.04$\kB & 116\,B & 11.9\,ms & FIPS~203 ML-KEM-768 \\
\midrule
Linear Module-LWE \texttt{Rank::K4} & 100 & $2f = 66$ & 2,808\,B & 0.61\MB{} p2p & 2,891\,B & 0.17\,ms/sh & 128.8\,c / 116.9\,q Hint-MLWE \\
Linear Module-LWE \texttt{Rank::K4} & 1,000 & $2f = 666$ & 2,808\,B & 6.17\MB{} p2p & 2,891\,B & 0.17\,ms/sh & 128.8\,c / 116.9\,q Hint-MLWE \\
Linear Module-LWE \texttt{Rank::K4} & 2,000 & $2f = 1{,}332$ & 2,808\,B & 12.39\MB{} p2p & 2,891\,B & 0.17\,ms/sh & 128.8\,c / 116.9\,q Hint-MLWE \\
Linear Module-LWE \texttt{Rank::K5} & 100 & $2f = 66$ & 3,448\,B & 0.73\MB{} p2p & 3,531\,B & 0.17\,ms/sh & 167.7\,c / \textbf{152.1\,q} Hint-MLWE \\
Linear Module-LWE \texttt{Rank::K5} & 1,868 & $2f = 1{,}244$ & 3,448\,B & 13.97\MB{} p2p & 3,531\,B & 0.17\,ms/sh & 167.7\,c / \textbf{152.1\,q} Hint-MLWE \\
\texttt{RoundBook::layer} precommit ($k{=}4$) & 100 & $f = 33$ & 2,808\,B & +3.3\MB/ep & 6,002\,B layer & 0 extra rds & + SHAKE/Keccak ROM \\
\bottomrule
\end{tabular}
{\footnotesize\par\smallskip $^\dagger$At $n=2{,}000$ (1,536 keys), base packed traffic (943\,B) predates 34 $r$-rows
and leaf salts; Ligero pre-coin binding adds 56.7\,B/key and anchored release is measured on the current code with all
666 corrupt votes wrong.\par}
\end{table*}

\para{Committees above $n = 2{,}000$: sparse dealing.} Two limits stop the packed protocol of
Section~\ref{sec:packed} near $n = 3{,}000$, and ML-KEM forces neither. First, validator and slot points
are distinct elements of $\GF(3329)$, so $n + \ell \le 3{,}329$. Sharing over the quadratic extension
$\GF(3329^2) = \GF(3329)[u]/(u^2 - 3)$ offers $11{,}082{,}240$ nonzero points at 3\,bytes a share. Second, every
validator deals to every other, so traffic per validator per key grows linearly in $n$ once the packing width $\ell$
stops growing with it. But \emph{Deal} only has to supply sharings that no coalition knows, and the Vandermonde
extraction of Section~\ref{sec:unpacked} turns $m$ dealings of which at most $t$ are corrupt into $m - t$ uniform
ones for any $m$; nothing requires $m = n$. \texttt{crates/pqtr-sparse} therefore draws the dealers by sortition
over one-time credentials whose owners an epoch shuffle of the roster hides, so that an adaptive adversary cannot
turn its $f$ corruptions on the winners. At $n = 100{,}000$ an expected $3{,}242$ validators deal, more than
$1{,}528$ of them are corrupt with probability at most $2^{-128}$, and one round of dealings (one polynomial per
dealer) yields $1{,}714$ uniform sharings in expectation and at least $64$ when every corrupt winner stays silent. What still grows with $n$ is a
dealer's own work, the evaluation of each polynomial at all $n$ validator points. The group $\GF(3329^2)^{\times}$
has order $2^9 \cdot 3^2 \cdot 5 \cdot 13 \cdot 37$, so its largest radix-2 subgroup has only $512$ points; placing
the validators on a geometric progression $G^{2j}$ lets Bluestein's identity~\cite{bluestein1970linear} $2jk = j^2 + k^2 - (j-k)^2$ turn the
evaluation of a degree-$D$ polynomial into one convolution of length $n + 2D$, computed exactly modulo a 61-bit NTT
prime (\texttt{BluesteinFp2Domain}; 20.6\,ms per polynomial at $n = 100{,}000$ on one isolated Zen~5 core at 4.0\,GHz).

The crate runs such a session end to end: sortition and the cut of winning tickets, the dealing, each seat's
pre-coin commitment (Section~\ref{sec:packed}) to the shares it received, one opened random combination per seat,
a public test that the opened values lie on one polynomial of degree $f + \ell - 1$ (six random dual-code checks; a
set of values off every such polynomial passes with probability at most $3329^{-12} < 2^{-140}$), and the
extraction, whose outputs reconstruct from disjoint sets of seats to the same Vandermonde combination of the dealers'
secrets. With a 40-bit sortition target, sessions at $n = 64$ ($60$ dealers) and $n = 256$ ($196$ dealers) take
0.42\,s and 2.64\,s for all seats in one process, and a seat receives 15.5\kB{} and 63.3\kB{} of envelopes and
posts a 15.5\kB{} and 16.1\kB{} check. These runs show that \emph{Deal} can be replaced. They do not carry the
later rounds of Section~\ref{sec:packed} to the extension field, and a rejected session does not say whether a
dealer or a seat caused it. The cost at large $n$ is therefore \emph{modelled}, not measured
(Appendix~\ref{app:sparse}): a key costs a validator $1{,}425$\,B at $n = 100{,}000$ ($3{,}724$\,B when every
corrupt winner is silent), against 51.6\kB{} for all-validator dealing over the same field, a factor of $36$. The
factor is $2.0$ at $n = 2{,}000$ and $1.0$ at $n = 100$, where nearly every validator wins the sortition, so below
$n \approx 2{,}000$ the dense protocol of Section~\ref{sec:packed} remains the one to run.

\para{Related work.} \emph{Exact lattice keys via MPC.} Rotaru et al.~\cite{rotaru2022actively}, Dahl et
al.~\cite{dahl2023noah}, and Bootland et al.~\cite{bootland2025threshold} generate exact $\CBD$ BGV/BFV/TFHE keys from
quadratic-residue bits; Bootland et al.\ tolerate $t < n/3$ via robust DN07~\cite{damgard2007scalable} computation,
whereas we separate pre-output identifiable abort~\cite{ishai2014identifiable,baum2020efficient} (with sealed on-chain
relays) from guaranteed output after erasure and pack across keys~\cite{escudero2022turbopack}. Quorus~2.0~\cite{bienstock2026quorus}
and Triptych~\cite{li2026triptych} generate exact FIPS~204 ML-DSA keys at $t < n/2$ (with rejection circuits and
unidentified abort) or $t < n$, whereas FIPS~203 $\CBD_2$ requires only one squaring per bit and we machine-check
adaptive security with erasures. Ta et al.~\cite{ta2026threshold} run semi-honest MPC decapsulation on dealer-shared
ML-KEM keys, and Ladon~\cite{sedghighadikolaei2027ladon} uses an authority plus TEEs on non-standard parameters; whole
key release moves all work offline and keeps senders on stock FIPS~203.

\emph{Lattice DKGs, threshold KEMs, and projection bounds.} Espitau, Niot, and Prest~\cite{espitau2024flood}, Yang et
al.~\cite{yang2025robust}, and Abraham et al.~\cite{abraham2026lattice} build lattice DKGs at thresholds $\le f$ by
bounding each dealer's projection separately. Sharing at degree $2f$ among $3f+1$ parties~\cite{das2022practical} and
bounding the \emph{signed sum} via a post-commit common projection---scaling a 20-bit modulus from $n \le 105$ to
$n \le 2{,}457$---is new. Lemma~\ref{lem:detect} removes the heuristic Gaussian substitution of~\cite{gentry2022practical,lyubashevsky2022lattice,jeudy2026compact,beullens2022labrador}
(whose constant 30 Wang and Xiang~\cite{wang2026leash} refuted at 1,024 unshifted rows) and avoids the $\sqrt{m}$
dimension loss of Klooß et al.~\cite{klooss2025rok}, giving the first proved shifted Euclidean lower-tail bound at 256
rows and $q \ge 40b$. Unlike interactive threshold lattice decryption~\cite{bendlin2010threshold,boneh2018threshold,boudgoust2023simple,micciancio2023simulation,cini2025pilvi,lapiha2025lattice,boudgoust2026indcca,hwang2026proving}
(ciphertexts of 14--540\,KiB, bounded queries or noise flooding), whole-slot release yields 1,088--3,448\,B ciphertexts
for unbounded encryptions per slot, and unlike pairing-based consensus encryption~\cite{gailly2023tlock,dziembowski2024shutter,fairblock2026fairyring,fernando2025trx}
is post-quantum.

\emph{Proximity gaps, pre-coin binding, and mechanized proofs.} Ben-Sasson et al.~\cite[Theorem~3.1, \S8.1]{bensasson2020proximity}
prove unique-decoding adaptive late-corruption soundness; our contributions are diagnosing the degree-$2f$ dealt-blind
failure, the assembled degree-$f$ blind (\isa{assembled\_blind\_late\_sound\_3329}), honest-committer proximity-free
Ligero binding~\cite{ames2017ligero} (\isa{precoin\_bound\_check\_late\_sound\_3329}), and anchored release. EasyCrypt
and Isabelle developments verify standalone ML-KEM/Kyber~\cite{almeida2024formally,kreuzer2024verification}, QROM
FO~\cite{unruh2020post}, and secret sharing~\cite{eldefrawy2019high,wuyunsiqin2026every}; to our knowledge, ours are
the first machine-checked proofs of dealer-free lattice key generation.

\section{Limitations, Reproducibility, and Disclosure}\label{sec:limits}

\para{Limitations.} (1)~\emph{Models vs.\ code:} Packed active security is machine-checked per module (including
Theorem~3 pre-coin binding) rather than as one 34-round composed game, and \texttt{AnchorEntry::admits} and
\texttt{SealedRelay} are proved on paper rather than inside \isa{Release\_Decoder}/\isa{Replay\_Read}. Both Rust crates
execute in one process without network sockets or constant-time side-channel audits, and stack copies outside explicit
\texttt{zeroize} calls are not tracked. (2)~\emph{Synchrony and liveness:} Round finality, the erasure wait $\Delta$,
and timely private delivery (in \texttt{pqtr-tske}, late private deals answered on the board are public, making
synchrony a secrecy assumption against $2f$ coalitions) are assumed. At degree $2f$, release requires all $2f+1$ honest
validators when $f$ are silent; in packed \texttt{pqtr-mpc}, $> 11$ absent validators at $n=100$ trigger the 9.7\kB/key
on-chain opening fallback. (3)~\emph{Assumptions and FIPS~203 scope:} \texttt{pqtr-mpc} outputs valid, exact-distribution
ML-KEM-768 keys, not keys from a single module's NIST-approved seed DRBG; \texttt{pqtr-tske} rests on binomial
Hint-MLWE with 512 hints and an unpredictable Phase-4 beacon $b_2$ in the QROM, and enabling \texttt{RoundBook::layer}
lowers collusion privacy from $2f$ to $f$. (4)~\emph{Sparse dealing:} the cohort protocol of
Section~\ref{sec:eval} is in none of the Isabelle sessions and is not composed with the 34-round packed session.
\texttt{pqtr-sparse} runs the dealing step only, in one process, and has been run at $n \le 256$; its bytes per
key at larger $n$ are a cost model, and it has no dispute path. Its secrecy against adaptive corruption assumes what the crate
takes as interfaces: a shuffle of the ticket roster whose order no party knows, and delivery of dealings that does
not reveal the dealer to the receiving seat. The bound on corrupt winners is a binomial tail computed in floating
point with outward rounding. The Lean~4 module \texttt{PanZk.Bushel.SparseDealing} machine-checks a weaker counting
fact about such cohorts, that of all sets of $81$ seats at most a $2^{-128}$ fraction lie inside any $f$ corrupt
ones (\lean{anonymous\_sortition\_128bit\_survivor\_bound}, \lean{rank\_closed\_cut\_128bit\_survivor}),
and a Chernoff bound for binomial tails (\lean{binTailW\_chernoff}) that is not instantiated at this cohort's
thresholds; it has nothing about the extraction or the extension-field evaluator, which is tested against Horner
evaluation.

\para{Reproducibility and disclosure.} The companion archive provides all 12 Isabelle2026/CryptHOL sessions, both Rust
crates (\texttt{pqtr-mpc}, \texttt{pqtr-tske}) with unit, fuzz, mutation, and SML conformance suites,
\texttt{pqtr-sparse} with the Lean~4 module \texttt{PanZk.Bushel.SparseDealing}, lattice-estimator
scripts, and saved benchmark outputs. Under the IACR Policy on the Use of Artificial Intelligence Tools, this article
is designated \textbf{Predominantly AI-generated work}: AI systems (Anthropic Claude, Google Gemini, and OpenAI Codex)
performed the bulk of the mathematical derivations, Isabelle/CryptHOL mechanizations, Rust implementations, audits, and
prose drafting under Ember Arlynx's architectural direction, problem formulation, and critique. Ember Arlynx assumes
full responsibility for the work's accuracy and integrity. This research prototype has not been externally audited and
must not be deployed to protect production assets.

{\footnotesize
\bibliographystyle{abbrvunsrt}
\bibliography{refs}
}

\appendix
\raggedbottom
\section{Full formal statements}\label{app:statements}

This appendix states every formal theorem summarized in Section~\ref{sec:proved} together with its Isabelle2026
theory name across the twelve CryptHOL sessions of the development: \isa{Threshold\_MLKEM\_Release},
\isa{MPC\_Adaptive}, \isa{MPC\_Active}, \isa{Consensus\_Coupling}, \isa{Consensus\_Release\_A}, \isa{Release\_E2E},
\isa{Consensus\_Models\_E2E}, \isa{TSKE\_Release}, \isa{FO\_Transform}, \isa{TSKE\_CCA}, \isa{TSKE\_Compose}, and
\isa{TSKE\_E2E}. Throughout, $d$ denotes Shamir degree ($f$ in Section~\ref{sec:unpacked}; $2f$ in
Section~\ref{sec:tske}), $C$ a corrupted set, $H$ an honest set, and $\mathrm{pt}(j)$ validator $j$'s evaluation
point.

\subsection{Degree-\texorpdfstring{$f$}{f} ML-KEM distribution and adaptive simulation}\label{app:adaptive}

\para{Theories \isa{Sqrt\_Bits}, \isa{Sqrt\_Bits\_3329}, \isa{MLKEM\_Keygen}, \isa{Row\_Select}, \isa{Shared\_Z}.}

\begin{athm}[\isa{square\_and\_bit}, \isa{mlkem768\_secret\_and\_error\_exact}, \isa{mpc\_pool\_exact}]
For odd prime $p$ and $x$ uniform on $\{1, \dots, p-1\}$, $(x^2, [x \le (p-1)/2])$ is distributed as a uniform
nonzero square paired with an independent fair bit. Over $\GF(3329)$, 6,144 independent draws yield 6,144 uniform
nonzero squares jointly independent of 1,536 independent $\CBD_2$ coefficients, and a batch of slots equals
independent uniform squares paired with ideal ML-KEM key generation and Shamir sharing.
\end{athm}

\begin{athm}[\isa{select\_bits\_fair}, \isa{z\_of\_uniform}]
Conditioned on at least $k$ nonzero draws among $N$ uniform elements of $\GF(3329)$, all $N$ opened squares and the
first $k$ extracted bits are distributed as the opened squares paired with $k$ independent fair bits. For uniform
$r \in \GF(3329)^k$, the statistical distance between $(\sum_{i<k} r_i q^i) \bmod 2^{256}$ and uniform on
$\{0, \dots, 2^{256}-1\}$ is at most $\zeta_k = b(2^{256}-b)/(q^k \cdot 2^{256})$ with $b = q^k \bmod 2^{256}$
($\zeta_{34} < 2^{-148}$).
\end{athm}

\para{Theories \isa{Threshold\_Release}, \isa{Adaptive\_Sim}, \isa{Core\_Protocol}, \isa{Attempts},
\isa{Full\_State}, \isa{Dealt\_Session}, \isa{Erase\_Order}.}

\begin{athm}[\isa{release\_exact}, \isa{core\_real\_is\_ideal}, \isa{attempts\_real\_is\_ideal},
\isa{full\_state\_real\_is\_ideal}, \isa{dealt\_real\_is\_ideal}]
In the $M$-slot release game at degree $d < n \le 3328$, adversary advantage equals $M \cdot \Adv^{\cca}(\mathcal{R}(\mathcal{A}))$.
When all honest validators erase pre-opening state before any $\that$ share becomes visible (\isa{no\_full\_state\_once\_visible};
whereas per-party uncoordinated erasure fails, \isa{per\_party\_rule\_insufficient}), the unpacked session with
adaptive corruptions, up to $\kappa$ published aborts per key, check openings, square messages, and Vandermonde-extracted
multi-dealer rows equals the ideal release game run by an explicit simulator.
\end{athm}

\subsection{Active checks, assembled blind, and pre-coin binding}\label{app:active}

\para{Theories \isa{Check\_Sound}, \isa{Degree\_Check}, \isa{Active\_Checks}, \isa{Core\_Active}, \isa{Wire\_Active},
\isa{GF3329\_Ext}, \isa{Late\_Check}, \isa{Assembled\_Blind}.}

\begin{athm}[\isa{degree\_check\_sound}, \isa{degree\_zero\_check\_sound}, \isa{core\_active\_secure}]
For error vectors fixed before uniform $\gamma \in (\GF(3329)^{13})^R$, any off-degree row (or degree-$2d$ row not
vanishing at zero) passes on $H$ with probability $\le 3329^{-13}$. With a deviating set $A_0$ ($|A_0| \le d$,
$2d + |A_0| < n$) fixed before each attempt, every deviation is either a valid input translation preserving uniform $r$
(\isa{wire\_valid\_rows}, \isa{wsh\_measure}, \isa{r\_stays\_uniform}) or caught except with probability $3329^{-13}$,
bounding advantage by $M \cdot \Adv^{\cca} + 2M(\kappa+1)/3329^{13}$.
\end{athm}

\begin{athm}[\isa{fm\_irreducible}, \isa{gf13\_basis}, \isa{c1\_error\_caught\_late\_3329}]
$X^{13} - 2$ is irreducible over $\GF(3329)$, equipping $\GF(3329)[X]/(X^{13}-2)$ with a 13-element basis over
$\GF(3329)$. For finite $H$ with injective points and $2e + k + 1 \le |H|$, the probability over uniform
$\gamma \in (\GF(3329)^{13})^R$ that some late corruption set $S \subseteq H$ ($|S| \le e$) leaves a row off degree $k$
on $H \setminus S$ while all 13 coordinate combinations have degree $\le k$ on $H \setminus S$ is at most
$\bigl(R((2e + k + 1)e + 1) + e\bigr) / 3329^{13}$.
\end{athm}

\begin{athm}[\isa{unique\_decoding\_on}, \isa{asm\_blind\_freedom\_uniform}, \isa{assembled\_blind\_poly\_fixed},
\isa{assembled\_blind\_late\_sound\_3329}, \isa{assembled\_blind\_all\_posts\_late\_sound\_3329}]
When $2e + f + 1 \le |H|$ and $2f + 1 + e \le |H|$: (i)~any row in $\mathrm{deg\_on}(f, H \setminus S)$ determines a
unique polynomial $P = \mathrm{decoded\_poly}(f, e, H, w)$ independent of $S$; (ii)~given $c \le f$ corrupted shares,
the assembled blind freedom $(h_0, \dots, h_{f-1}) \mapsto \sum_{l<f} X^l h_l(X)$ maps uniform degree-$\le(f-c)$ tuples
to the exact uniform distribution on polynomials of degree $\le 2f - c - 1$; and (iii)~for any joint coin distribution
$\mu$ with uniform marginals over $\GF(3329)^{13 \times R}$ and $\GF(3329)^{13 \times M_{\mathrm{sq}}}$, the probability
that some $S \subseteq H$ ($|S| \le e$) passes both C1 and the assembled-blind square check C3 while any row is off
degree $f$ on $H \setminus S$ or any shared bit-candidate polynomial on $H \setminus S$ violates $P_m(0)^2 = y_m$ is
at most $\bigl(R((2e + f + 1)e + 1) + e + 1\bigr) / 3329^{13}$ ($< 2^{-124}$ at $n = 100, R = 50{,}043$,
\isa{unpacked\_late\_numbers\_100}; checked instance \isa{assembled\_blind\_instance\_7}).
\end{athm}

\begin{athm}[\isa{precoin\_bound\_poly\_check\_late\_sound}, \isa{precoin\_bound\_check\_late\_sound\_3329},
\isa{ligero\_honest\_committer\_subset\_sound}, \isa{ligero\_numbers\_3329}, \isa{two\_words\_to\_many\_rows}]
Let $H_c \subseteq P$ be the validators honest when \emph{Commit} closes. If an adaptive post-coin adversary
$\mathcal{A}(\gamma)$ choosing $(S, \mathit{post})$ ($S \subseteq H_c, |S| \le e$) produces an accepted forged check
value $\mathit{post}(j) = \mathrm{Some}\,v \ne u_{\mathrm{true}}(\gamma, j)$ for some $j \in H_c$ with probability at
most $\varepsilon_{\mathrm{bind}}$, then any all-or-abort check on $P$ whose restriction to $H_c$ has static error
$\varepsilon_{\mathrm{static}}$ passes with probability at most $\varepsilon_{\mathrm{bind}} + \varepsilon_{\mathrm{static}}$
at \emph{every} degree $k$ (specifically $\varepsilon_{\mathrm{bind}} + 3329^{-13}$ for any linear degree-$k$ check over
$\GF(3329)^{13}$, covering $D, D_s, D_c \le 2f$; checked instance \isa{precoin\_bound\_instance\_dc5}). For an honest
Ligero committer, any $q' \ne q_{\mathrm{true}}$ of degree $\le d$ agrees with $q_{\mathrm{true}}$ on all $t$ columns
of a uniform $t$-subset of $\mathrm{Cols}$ with probability $\binom{|\mathrm{agree}|}{t}/\binom{|\mathrm{Cols}|}{t} \le
(d / |\mathrm{Cols}|)^t$, which at $(d, |\mathrm{Cols}|, t) = (293, 3072, 39)$ is $< 2^{-132}$. Finally, if every pair
of words has at most $B$ bad scalars in $\mathbb{K}$, $M$ rows with i.i.d.\ uniform challenges in $\mathbb{K}$ fail
mutual correlated agreement with probability $\le MB/|\mathbb{K}|$.
\end{athm}

\begin{table}[t]
\caption{Conditional Johnson-radius bounds ($R = 6{,}192$ rows, $|K| = 3329^{13} \approx 2^{152.1}$, $e = f$) if
packed checks ran without \texttt{ligero.rs} pre-coin binding (via \isa{two\_words\_to\_many\_rows}). $D_c$ ($55$ and
$1{,}048$) exceeds the Johnson radius at both sizes.}\label{tab:johnson}
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Regime & deg.\ $k$ & $m_{\mathrm{GS}}$ & \cite{habock2025note} Thm.~2 & \cite{bensasson2025mutual} Thm.~4.6 \\
\midrule
$n = 100, D$ & 44 & 50 & $2^{-86}$ & $2^{-103}$ \\
$n = 100, D_s$ & 40 & 9 & $2^{-103}$ & $2^{-115}$ \\
$n = 2{,}000, D$ & 857 & 27 & $2^{-84}$ & $2^{-103}$ \\
$n = 2{,}000, D_s$ & 793 & 9 & $2^{-94}$ & $2^{-111}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Dispute, packed components, and consensus composition}\label{app:packedthm}

\para{Theories \isa{Dispute}, \isa{Replay\_Read}, \isa{Abort\_Blame}, \isa{Complete\_Unpacked}, \isa{Packed\_Chunk},
\isa{Packed\_Code\_Session}, \isa{Packed\_Refill}, \isa{Packed\_Square}, \isa{Packed\_Storage}, \isa{Packed\_Checks},
\isa{Packed\_Open}, \isa{Commit\_Hit}, \isa{Composed\_Keygen}, \isa{Composed\_Seeded\_Z}, \isa{Composed\_Dealt}.}

\begin{athm}[\isa{honest\_never\_blamed}, \isa{final\_never\_blamed}, \isa{unpacked\_failed\_check\_names\_someone},
\isa{run\_of\_sessions}]
An honest validator in time is neither blamed nor silent; a validator acting only after earlier rounds are final is
never blamed even if late; every failed unpacked check places at least one participant in $\mathrm{blamed} \cup
\mathrm{silent}$; and aborted sessions plus prior exclusions across committees never exceed $\sum_c f_c$.
\end{athm}

\begin{athm}[\isa{chunk\_active\_secure}, \isa{packed\_chunk\_secure}, \isa{refill\_bits\_fair},
\isa{packed\_square\_sound}, \isa{storage\_view\_private}, \isa{claim\_accepted\_sound}, \isa{commit\_program\_bound}]
Packed chunk sessions without deviations realize ideal multi-key generation (\isa{packed\_chunk\_real\_is\_ideal}) with
the code's squaring map (\isa{Packed\_Code\_Session}); spare-row refilling yields fair bits independent of opened
squares (overflow $< \binom{6192}{49}/3329^{49} < 2^{-165}$ on paper); 3-level compressed square checking catches any
false slot square with error $(1 + \sum (2g-2))/|K| = 109/3329^{13}$; tile transposition hides inputs against $\le f$
validators; king opening confirmation at quorum $\tau + D_c + 1$ has error $\le 3329^{-13}$ with chain fallback
returning identical keys (\isa{chain\_open\_value}); and classical ROM commitment programming fails with probability
$\le Q/3329^{22}$.
\end{athm}

\begin{athm}[\isa{core\_tendermint\_int\_z\_seeded\_while\_undecided},
\isa{dealt\_tendermint\_int\_z\_once\_decided\_otherwise}]
Composing adaptive unpacked ML-KEM generation with Tendermint decision release bounds adversary advantage on undecided
or conflicting-decision slots by $M(\Adv^{\cca}_{\mathrm{KG}} + \delta_0 + \delta_1 + 2\zeta_{34})$ (and $M(\Adv^{\cca} +
2\zeta_{34})$ in the multi-dealer session).
\end{athm}

\subsection{Degree-\texorpdfstring{$2f$}{2f} Module-LWE and precommit layer}\label{app:tskethm}

\para{Theories \isa{TSKE\_Dealers}, \isa{TSKE\_Signs}, \isa{TSKE\_KEM}, \isa{TSKE\_Avail}, \isa{TSKE\_Verify},
\isa{TSKE\_Compose\_2f}, \isa{FO\_Transform}, \isa{TSKE\_CCA}, \isa{TSKE\_E2E}, \isa{Round\_Key}, \isa{Round\_Curious},
\isa{Round\_Layer}, \isa{Round\_Joint\_Release}.}

\begin{athm}[\isa{all\_deal\_honest\_outside}, \isa{selected\_key\_short}, \isa{grinding\_bound},
\isa{decrypt\_identity}, \isa{wrong\_share\_detected\_checked}, \isa{slot\_key\_available}]
When $|D|$ validators deal, any coalition of $\le \min(2f, |D|-1)$ leaves an honest dealer outside ($f+1$ outside when
$|D| = 3f+1$). If one projection test accepts a vector of norm $> \ncap$ with probability $\le \epsilon$, selecting the
first passing sign vector among $N$ candidates across $q_H$ board queries accepts a key $> \ncap$ with probability
$\le q_H N\epsilon$. Decryption noise satisfies $\mathrm{Decompress}(c_2) - \ip{s}{c_1} = \mathrm{encode}(m) +
\ip{e}{r} + e_2 - \ip{s}{e_1} + c_{\mathrm{err}}$ ($\delta \le 2^{-128}$ for $\norm{(s,e)} \le 12{,}538$ by
sub-Gaussian union over 256 coefficients). A wrong committed release share verifies against $\Psi$ with probability
$\le q^{-8}$, and $2f+1$ honest shares reconstruct $s$ outside $n/q^8$.
\end{athm}

\begin{athm}[\isa{tske\_2f\_generation\_release\_is\_ideal}, \isa{fo\_cca},
\isa{tske\_e2e\_sealed\_while\_undecided}, \isa{tske\_e2e\_sealed\_once\_decided\_otherwise}]
Under surjective kept-plus-public linear maps (\isa{row\_from\_kept\_share}, \isa{mask\_pad}; checked instances over
$\GF(3329)$), single-dealer degree-$2f$ generation with adaptive state queries up to $2f$ ($f$ Byzantine, $f$ curious)
and Tendermint decision release equals ideal degree-$2f$ generation. Composed with explicit-rejection FO
(\isa{fo\_cca}) and Hint-MLWE + Module-LWE hops (\isa{cpa\_hint\_mlwe}, \isa{ct\_mlwe}), advantage is bounded by the
expression of Result~\ref{res:tskee2e}.
\end{athm}

\begin{athm}[\isa{losing\_layer\_below\_threshold}, \isa{one\_curious\_seat\_reaches\_the\_threshold},
\isa{height\_seed\_exposes\_losing\_layer}, \isa{layer\_secrecy}, \isa{round\_key\_release\_bound}]
In Tendermint, honest non-nil precommits within one round agree (\isa{honest\_precommits\_agree}); for any block
conflicting with a decision, at most $2f + c$ validators are corrupt, curious ($c$), or released that round's seed
($\le 2f$ for $c = 0$, whereas $c = 1$ or per-height seeds reach $2f+1$ at $f = 1$). Under immediate round-pad erasure,
composing all enumerated per-round layers with consensus adds $2\Adv^{\mathrm{ot}} + 4(q_K + n q_T)/q^{13} + 4n q_P /
2^{256}$ per (round, dealer) pair.
\end{athm}

\section{Secondary practitioner material}\label{app:secondary}

\subsection{Packed ML-KEM rounds, parameters, and anchored release times}\label{app:packed}

Tables~\ref{tab:prounds} and~\ref{tab:params} specify the steps and concrete parameters of packed \texttt{pqtr-mpc}
(\emph{measured} byte counts; arithmetic parameters \emph{exact}). With anchors enabled at $n = 100$ (96 keys), a
validator sends 4,655.0\,B/key before pre-coin binding (3,980.0\,B message bodies, 348.5\,B Merkle paths, 53.4\,B leaf
salts, 234.5\,B signed round roots, 38.6\,B other chain posts) plus 558.4\,B/key (553.7\,B measured in
\texttt{tests\_packed}) for the \texttt{ligero.rs} pre-coin opening. One aborted 96-key packed attempt and its replay
put 45.91\MB{} on the chain (41.54\MB{} dispute reveals, capped at $\le f$ aborts across the committee's lifetime);
answering one withheld deal costs 2,187\,B plus \texttt{SealedRelay} ML-KEM-768 encapsulation overhead with zero
re-run. Table~\ref{tab:time} gives \emph{measured} anchored release latencies at $n = 100$ and $n = 2{,}000$.

\begin{table}[!ht]
\caption{Logical steps of a packed \texttt{pqtr-mpc} session (each point-to-point step is followed by complaint/answer
rounds, totaling 34 rounds).}\label{tab:prounds}
\centering\small
\begin{tabularx}{\columnwidth}{@{}l>{\RR}X@{}}
\toprule
Step & Content \\
\midrule
Deal & Vandermonde-extracted families: bit candidates ($D$), tile triples ($D_c, D, D_s$), $\that$ masks ($D_c{-}\ell$),
  opening blind ($D_c$), $z$-rows ($f$), anchor masks ($D_s$), square masks ($2D{-}\ell$), double sharings ($D, 2D$) \\
Square, Announce & $2D+1$ validators send $x^2 + Z_{\mathrm{slots}} r$ to collectors; dead slots and spare squares posted \\
Roots & collectors distribute evaluations of $U$ ($1/\sqrt{y}$) and $C$ ($\sqrt{y}$); bit rows formed locally \\
TSend, TReturn & $D_c+1$ validators send masked $\shat$ tiles to kings; reduced degree-$D$ rows and degree-$D_s$ blocks returned \\
Commit & hashes of $\that$ opening and coins, salted anchor Merkle root, and 3,072-column Ligero witness root \\
Coin, MulSend/Ret & 3 levels of Goyal--Song product folding across rotating kings \\
Check & 10 core check values, $1$ anchor fingerprint $\psi$ per key, $2$ extra degree values, and $39$-column Ligero proof \\
Erase, Opening & quiet wait $\Delta$; king $\that$ claim confirmed by $t + D_c + 1$ members (or on-chain committed fallback) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[!ht]
\caption{Packed \texttt{pqtr-mpc} parameters and anchored vote quorums.}\label{tab:params}
\centering\small
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrr@{}}
\toprule
Parameter & $n = 100$ & $n = 2{,}000$ \\
\midrule
Fault bound $f$, $2f$ & 33, 66 & 666, 1,332 \\
Packing widths $(\ell, \ell_s)$ & 12, 8 & 192, 128 \\
Degrees $(D, D_s, D_c)$ & 44, 40, 55 & 857, 793, 1,048 \\
Square / opening quorum $(2D+1 = f + D_c + 1)$ & 89 & 1,715 \\
Anchored release quorum $(D_s + 1)$ & 41 & 794 \\
Fault + missing tolerance $(n - D_s - 1)$ & 59 & 1,206 \\
Anchored vote (share + 56\,B opening, pre-path) & 251\,B & 116\,B \\
Ligero pre-coin binding (8-chunk batch, B/gen.\ key) & 553.7\,B & 56.7\,B \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[!ht]
\caption{Measured anchored release time for one packed ML-KEM-768 key (\texttt{anchor-bench-after.out}), vs.\ legacy
list decoding (3,553--5,497\,ms at $n=2{,}000$ with $666$ wrong votes).}\label{tab:time}
\centering\footnotesize\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$n$ & sil. & wrong & miss. & valid & time (outcome) \\
\midrule
100 & 0 & 0 & 0 & 100 & 1.5\,ms (released) \\
100 & 0 & 33 & 0 & 67 & 1.0\,ms (33 named) \\
100 & 0 & 33 & 26 & 41 & 0.7\,ms (33 named) \\
100 & 0 & 33 & 27 & 40 & 0.6\,ms (\texttt{Insufficient}) \\
2,000 & 0 & 0 & 0 & 2,000 & 15.0\,ms (released) \\
2,000 & 0 & 666 & 0 & 1,334 & \textbf{11.9\,ms} (666 named) \\
2,000 & 0 & 666 & 540 & 794 & 9.6\,ms (666 named) \\
2,000 & 0 & 666 & 541 & 793 & 4.8\,ms (\texttt{Insufficient}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Sparse dealing above \texorpdfstring{$n = 2{,}000$}{n = 2,000}}\label{app:sparse}

Table~\ref{tab:sparse} gives the cohort sizes (\emph{computed}: binomial tails evaluated in floating point with
outward rounding) and the bytes per validator per key (\emph{modelled}) of sparse dealing in
\texttt{crates/pqtr-sparse}. The sortition probability is the least one for which, except with probability
$2^{-128}$ each, at most $t$ winners are corrupt and at least $t + 64$ honest validators win ($t + 17$ at $n = 100$);
extraction then yields at least $64$ uniform sharings per round of dealings. The model (\texttt{SparsePackedKemCost::analyze}) charges, for
a batch of $7{,}680$ keys: the shares a seat receives from each dealer with a Merkle path, a 32-byte salt and a
16-byte header per link; one signed sortition ticket (1,184-byte one-time signature) and one 32-byte root per
dealer on the chain; one pre-coin opening per validator; and the collector traffic of the later rounds, which are not
implemented over the extension field. A chunk of $\ell$ keys is taken to consume $6{,}192$
bit candidates, $768$ $\that$ masks, $34\ell$ $r$-rows, and about $372$ further sharings for storage triples and
checks. The dense column is the same model with all $n$ validators dealing and one
ML-DSA-65-signed round root each; it is not the measured traffic of Table~\ref{tab:compare}, which at $n = 2{,}000$
is $\approx 1.04$\kB{} per key in a 1,536-key session. Shares take 12 bits while $n + \ell \le 3{,}329$ and 24 bits
over $\GF(3329^2)$ above. Every figure of the table is printed by \texttt{sparse\_kem.py} of the archive, which
follows the two functions of the crate line by line; the sparse column at $n \ge 4{,}096$ is also printed by the
crate's benchmark. \emph{Measured} on one isolated Zen~5 core of an AMD Ryzen AI~9 HX~PRO~370 pinned at 4.0\,GHz
(one run, saved as \texttt{crates/pqtr-sparse/research/bench.out}), one \texttt{BluesteinFp2Domain} evaluation
of a degree-$f$ polynomial at all $n$ points takes 0.44\,ms at $n = 4{,}096$, 2.32\,ms at $n = 16{,}384$, 4.98\,ms at
$n = 32{,}768$ and 20.6\,ms at $n = 100{,}000$. The
sessions run end to end (\emph{measured}, 40-bit sortition target, 8 data polynomials per dealer, all seats in one
process) are $n = 64$, $\ell = 8$: 60 dealers, 39 extracted sharings per data polynomial, 417.9\,ms, 15,540\,B of
envelopes received and a 15,528\,B check posted per seat; and $n = 256$, $\ell = 32$: 196 dealers, 111 sharings,
2,642.5\,ms, 63,308\,B and 16,051\,B.

\begin{table}[!ht]
\caption{Sparse dealing: expected dealers and corrupt-winner bound $t$ (\emph{computed}), and bytes per validator
per key (\emph{modelled},
$7{,}680$-key batch). ``Silent'': every corrupt winner withholds its dealing.}\label{tab:sparse}
\centering\footnotesize\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & $\ell$ & dealers & $t$ & sparse & silent & dense & ratio \\
\midrule
100 & 16 & 99.9 & 33 & 2,772 & 3,315 & 2,795 & 1.0 \\
2,000 & 256 & 1,323.5 & 587 & 606 & 995 & 1,214 & 2.0 \\
4,096 & 384 & 1,920.4 & 880 & 922 & 2,045 & 2,378 & 2.6 \\
16,384 & 384 & 2,819.9 & 1,321 & 1,220 & 3,152 & 8,557 & 7.0 \\
100,000 & 384 & 3,242.0 & 1,528 & 1,425 & 3,724 & 51,644 & 36.2 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Degree-\texorpdfstring{$2f$}{2f} projection constants, CPU breakdown, and precommit layer}\label{app:lemma}

Table~\ref{tab:lemmas} compares Lemma~\ref{lem:detect} (\emph{proved}) against prior projection bounds, and
Table~\ref{tab:tske-detail} gives \emph{measured} single-thread validator CPU and \texttt{RoundBook::layer} wire
breakdowns for \texttt{pqtr-tske}. At $\ell \in \{192, 256, 384, 512\}$ rows, Lemma~\ref{lem:detect} yields $\rho =
\{11.80, 27.86, 61.19, 97.43\}$ at $2^{-128}$ and $\{9.83, 25.46, 58.68, 94.12\}$ at $2^{-136}$. Neighbouring NTT
primes $q \in \{557{,}057, 638{,}977, 737{,}281, 786{,}433\}$ all pack at 20 bits and carry all-dealing committees up
to $n \in \{1{,}151, 1{,}514, 2{,}016, 2{,}293\}$ at $k = 4$. Finding two distinct short secrets $(s, e) \ne (s', e')$
satisfying~\eqref{eq:keyvalid} for the same $t$ requires a vector of norm $\le 25{,}076$ in the $q$-ary lattice
$A_\sigma \Delta s + \Delta e = 0$ (386.3 classical / 350.6 quantum Core-SVP bits).

\begin{table}[!ht]
\caption{Euclidean lower-tail bounds $\Pr[\norm{Rx + y \bmod q}^2 \le \rho b^2]$ for $\norm{x} \ge b$ in dimension
$m$.}\label{tab:lemmas}
\centering\small\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}p{1.65cm}l>{\RR}p{1.55cm}>{\RR}X@{}}
\toprule
Bound & Shift & Modulus & $\rho$, rows, status \\
\midrule
\cite{gentry2022practical} Cor.~3.3 & no & $q \ge 45mb$ & $30$ at 256, $2^{-128}$; heuristic \\
\cite{lyubashevsky2022lattice} Lem.~2.9 & yes & $q \ge 41mb$ & $6.5$ at 256, $2^{-128}$; heuristic \\
\cite{beullens2022labrador} Lem.~4.2 & no & $q \ge 125b$ & $30$ at 256; refuted by~\cite{wang2026leash} \\
\cite{wang2026leash} Thm.~4.2 & no & $q \ge 250b$ & $120$ at 1,024, $2^{-164}$; proved \\
\cite{klooss2025rok} Lem.~5 & no & any $q$ & $7.5/m$ at 256, $2^{-128}$; proved \\
Lemma~\ref{lem:detect} & yes & $q \ge 40b$ & $27.86$ ($2^{-128}$), $25.46$ ($2^{-136}$) at 256; proved \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[!ht]
\caption{Measured \texttt{pqtr-tske} ($k = 4$) per-validator single-thread CPU and \texttt{RoundBook::layer} precommit
wire sizes (1 slot of a 64-slot pool; 1,024-round epoch).}\label{tab:tske-detail}
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrrr@{}}
\toprule
Metric & $n = 100$ & $n = 1{,}000$ & $n = 2{,}000$ \\
\midrule
Sample, share, commit (Phases 1--2) & 0.010\,s & 0.066\,s & 0.128\,s \\
Verify board posts (Phases 2, 5, 6) & 0.036\,s & 0.367\,s & 0.765\,s \\
Verify $n$ share vectors \& points (Phases 3, 7) & 0.005\,s & 0.103\,s & 0.283\,s \\
Sums, Phase-6 post, signs, erasure & 0.013\,s & 0.063\,s & 0.131\,s \\
Total CPU / key (1 thread) & 0.064\,s & 0.601\,s & 1.308\,s \\
Board bytes read (1-slot batch) & 0.85\MB & 56.54\MB & 219.64\MB \\
\midrule
Layer round-key part (seed, corrections, tags) & 2,896\,B & --- & 51,064\,B \\
Precommit with sealed share + ML-DSA sig & 9,406\,B & --- & 57,574\,B \\
Layer build / first-open latency & 0.12 / 0.15\,ms & --- & 30.3 / 9.5\,ms \\
Epoch pairwise pad grants per validator & 3.3\MB & --- & 66.5\MB \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}